\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{thm-restate}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage{algorithm,algpseudocode,tikz,tcolorbox}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdfauthor={Nisarg Shah},pdftitle={Proportional Cake Cutting With Linear Cuts and Near-Linear Evaluations},pdfsubject={Cut and evaluation queries in proportional cake cutting and burnt cake cutting}}
\usepackage[nameinlink]{cleveref}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\crefname{algorithm}{algorithm}{algorithms}
\Crefname{algorithm}{Algorithm}{Algorithms}
\crefname{definition}{definition}{definitions}
\newtcolorbox[auto counter,crefname={open question}{open questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}

\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\makeatletter
\def\theHALG@line{\thealgorithm.\arabic{ALG@line}}
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother
\title{Proportional Cake Cutting With Linear Cuts and Near-Linear Evaluations}
\author{Nisarg Shah\\University of Toronto}

\begin{document}
\maketitle

\begin{abstract}
In proportional cake cutting, each of $n$ agents must receive at least $1/n$ of her value for the cake. In proportional burnt cake cutting, the whole cake must be assigned, and each agent must receive at most $1/n$ of her cost for it. How many evaluation queries does a deterministic protocol need when only linearly many cut queries are available? For every fixed $\delta>0$, we give deterministic protocols for both problems that use $O(n)$ cuts and $O(n^{1+\delta})$ evaluations. If each agent need only receive $(1-\varepsilon)/n$ of her value, or at most $(1+\varepsilon)/n$ of her cost, for a fixed $0<\varepsilon<1$, then $O(n)$ cuts and $O(n\log n)$ evaluations suffice; for the cake, this answers a question of Woeginger and Sgall. These protocols give each agent at most one interval, and for both problems the second bound is optimal among all deterministic protocols with $O(n)$ cuts. When the agents' measures of every piece are within a fixed factor $K$ of one another, $O(n)$ cuts and $O(n\log n)$ evaluations suffice for exact proportionality, even if the protocol does not know $K$. We show that every deterministic protocol needs $\Omega(n\log n)$ queries in total, even when the ratio of any two agents' measures of any piece is arbitrarily close to one, so this evaluation bound is optimal for every fixed $K>1$ among deterministic protocols with $O(n)$ cuts. If every agent assigns positive measure to every interval of positive length, a randomized protocol for exact proportionality with connected pieces uses $O(n)$ cuts on every execution and $O(n\log n)$ evaluations in expectation. For burnt cake, the first and last of these results follow from a reduction from cake cutting that preserves the number of cuts.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Lean verification:}\newline\href{https://github.com/nisarg89/Lean/tree/main/manuscripts/CutEvalTradeoff}{\nolinkurl{github.com/nisarg89/Lean/tree/main/manuscripts/CutEvalTradeoff}}

\noindent\textbf{Disclosure:} These results were generated by various OpenAI models leading up to \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}
In proportional cake cutting, $n$ agents divide the cake $[0,1]$, and each agent must receive a piece worth at least $1/n$ of her value for the cake. In proportional burnt cake cutting, the cake represents work that must all be assigned, and each agent must receive a piece that costs her at most $1/n$ of her cost for the cake. In the Robertson--Webb model, a protocol learns the agents' measures only through queries: a cut query asks an agent for a point at which a piece of a given measure ends, and an evaluation query asks her for the measure of a piece. We write $C$ and $E$ for the numbers of cut and evaluation queries.

The deterministic protocol of \citet{EvP84} uses $O(n\log n)$ cuts and no evaluations. \citet{AIMP26} achieved $O(n)$ cuts with $O(n^2)$ evaluations and asked for the optimal tradeoff between the two kinds of queries. The lower bound of \citet{EP11}, which \citet{CF20} also proved for pieces whose endpoints need not be cut points, implies that a deterministic protocol with $O(n)$ cuts needs $\Omega(n\log n)$ evaluations, even if it may give an agent several intervals.

For burnt cake, deterministic protocols need $\Theta(n\log n)$ queries, as discussed in \Cref{sec:related}, so a deterministic protocol with $O(n)$ cuts also needs $\Omega(n\log n)$ evaluations. The protocol of \citet{AIMP26} is designed for the cake.

\subsection{Our results}
We first consider arbitrary valuations and costs.

\begin{restatable}[Exact proportionality]{theorem}{exacttradeoff}\label{thm:unrestricted}
For every fixed $\delta>0$, there exist deterministic protocols in the Robertson--Webb model that return complete, proportional, and connected divisions of the cake and of the burnt cake using $O(n)$ cuts and $O(n^{1+\delta})$ evaluations.
\end{restatable}

For every fixed $\delta\in(0,1)$, \Cref{thm:unrestricted} improves asymptotically on the $O(n^2)$ evaluations of \citet{AIMP26} while retaining linearly many cuts. For every fixed $\delta$, however, the bound $O(n^{1+\delta})$ remains polynomially larger than the $\Omega(n\log n)$ lower bounds discussed above, and the constant in the linear cut bound grows as $\delta$ decreases. We close this gap in two settings: when proportionality is relaxed, and when the agents' measures are restricted.

\paragraph{From cake to burnt cake.} A cake protocol that returns complete, proportional, and connected divisions and uses only prefix queries yields a burnt-cake protocol with the same query bounds (\Cref{lem:copies}). The burnt-cake protocol simulates the cake protocol on $n-1$ consecutive copies of the cake, with cost as value. Each point has only $n-1$ copies, so some agent's virtual piece contains none of them, and the point is assigned to such an agent in a way that keeps every piece connected. Applied to Late--Early completion, which follows the algorithm of \citet{AIMP26}, the reduction gives a deterministic burnt-cake protocol with $O(n)$ cuts and $O(n^2)$ evaluations. It also gives the burnt-cake parts of \Cref{thm:unrestricted,thm:randomized}. It does not give the other burnt-cake results: with normalized costs, a cake guarantee of $(1-\varepsilon)/n$ yields only the cost bound $1-(n-1)(1-\varepsilon)/n=(1+(n-1)\varepsilon)/n$, which loses a factor of $n-1$ in the approximation error, and the protocol behind \Cref{thm:similar} can return disconnected pieces. We prove these results separately.

\paragraph{Relaxing proportionality.} \citet{SW07} gave a deterministic protocol that gives each agent a single interval worth at least $(1-\varepsilon)/n$ using $O(n)$ cuts for every fixed $\varepsilon$; its preliminary version \citep{WS04} states a bound of $O(n^2)$ evaluations and asks whether a deterministic protocol for this guarantee can use $O(n)$ cuts and only $O(n\log n)$ evaluations. Our second theorem answers this question affirmatively and gives the same bounds for burnt cake.

\begin{restatable}[Approximate proportionality]{theorem}{approxdivision}\label{thm:approximate}
For every fixed $\varepsilon\in(0,1)$, there exist deterministic protocols in the Robertson--Webb model that return a complete, connected, and $(1-\varepsilon)$-proportional division of the cake and a complete, connected, and $(1+\varepsilon)$-proportional division of the burnt cake using $O(n)$ cuts and $O(n\log n)$ evaluations. The evaluation bound is optimal for both problems: every deterministic protocol that always returns a complete $(1-\varepsilon)$-proportional division of the cake, or always returns a complete $(1+\varepsilon)$-proportional division of the burnt cake, and uses $o(n\log n)$ cuts must make $\Omega(n\log n)$ evaluations in the worst case.
\end{restatable}

For the cake, the optimality claim follows from known lower bounds: the lower bound of \citet{EP11} applies to every constant fraction of the proportional share, and so does the argument of \citet{CF20}, which only requires every agent to receive a piece of positive value. For burnt cake, \citet{FH18} state their lower bound for exact proportionality. Their proof extends to $(1+\varepsilon)$-proportionality, and together with the endpoint argument of the companion paper \citep{RPC26}, this shows that every deterministic protocol that returns complete $(1+\varepsilon)$-proportional divisions of the burnt cake needs $\Omega(n\log n)$ queries (\Cref{prop:approx-burnt-lower}).

\paragraph{Restricting measures.} A set of agents is \emph{$K$-similar} if, for every measurable piece, each agent in the set measures it at most $K$ times as much as any other agent in the set. Similarity reduces the number of evaluations, even when some agents have arbitrary measures.

\begin{restatable}[Similar measures]{theorem}{similarsummary}\label{thm:similar}
For every fixed $K\ge1$, if all but $b=O(n/\log n)$ agents are $K$-similar, there exist deterministic protocols in the Robertson--Webb model that return complete proportional divisions of the cake and of the burnt cake using $O(n)$ cuts and $O(n\log n)$ evaluations.
\end{restatable}

The protocols of \Cref{thm:similar} are given the set of similar agents but not $K$. For protocols that are also given $K$, \Cref{prop:mixed} makes the dependence on $K$ and $b$ explicit. To show that \Cref{thm:similar} is optimal, we adapt the construction of \citet{EP11} to agents whose measures are arbitrarily close to one another.

\begin{restatable}[Lower bound for similar measures]{theorem}{nearuniformlower}\label{thm:near-uniform-lower}
For every $\varepsilon>0$ and $K=1+\varepsilon$, any deterministic protocol in the Robertson--Webb model that returns a complete proportional division of the cake, or of the burnt cake, whenever all agents are $K$-similar must make $\Omega(n\log n)$ queries in the worst case, with a constant independent of $\varepsilon$.
\end{restatable}

In particular, such a protocol with $o(n\log n)$ cuts must make $\Omega(n\log n)$ evaluations in the worst case. Thus, for both problems and every fixed $K>1$, the evaluation bound in \Cref{thm:similar} is optimal among deterministic protocols using $O(n)$ cuts, even when $b=0$ and $K$ is known.

Finally, we consider randomized protocols. \citet{EvP84} gave a randomized protocol that gives each agent a single interval and uses $O(n)$ cuts in expectation; its expected number of evaluations is $\Theta(n\log n)$ \citep{WS07}. We show that, for both problems, the cut bound can be made to hold on every execution.

\begin{restatable}[Randomization with a guaranteed cut budget]{theorem}{randomizedbudget}\label{thm:randomized}
If all measures are hungry, there exist randomized protocols in the Robertson--Webb model that always return complete, proportional, and connected divisions of the cake and of the burnt cake using $O(n)$ cuts in every execution and $O(n\log n)$ evaluations in expectation.
\end{restatable}

For randomized protocols, it is the requirement of connected pieces that forces a superlinear number of queries. For connected divisions, every randomized protocol for either problem needs $\Omega(n\log n)$ queries in expectation on some input, as shown by \citet{APT26} for the cake in the restricted model of \citet{WS07} and extended to the Robertson--Webb model and to burnt cake in a companion paper \citep{RPC26}; the hard inputs have intervals of measure zero. If an agent may receive several intervals, the companion paper gives randomized protocols for both problems that use $O(n)$ cuts and $O(n)$ evaluations in expectation \citep{RPC26}. The two cut guarantees differ: a bound of $O(n)$ cuts in expectation allows rare executions with many more cuts, whereas \Cref{thm:randomized} bounds the number of cuts on every execution. Whether both guarantees can be achieved together is \Cref{oq:randomized}.

\subsection{Techniques}

\paragraph{Exact proportionality.} We build on the Late--Early algorithm of \citet{AIMP26}, which recursively splits an interval and its agents into two instances of a generalized proportional problem. We add a batch parameter $b$: by first asking $2b+1$ agents for marks, we ensure that both sides of a split receive at least $b$ agents, at a cost of $O(b)$ additional cuts. A stage starts with a bound on the largest group and ends when every group is smaller by a prescribed factor. Because every split in a stage separates many agents, the stage uses few splits, and each agent takes part in few of them. Once groups are small, Late--Early completion finishes each of them with a number of cuts linear in its size and a number of evaluations quadratic in its size. Balancing the group sizes over $\lceil2/\delta\rceil$ stages gives \Cref{thm:unrestricted}.

\paragraph{From cake to burnt cake.} Normalize every agent's cost of the current interval to one, and concatenate $m-1$ copies of the interval, where $m$ is the number of agents. A cake protocol run on these copies, with cost as value, gives each agent a virtual interval whose copied cost is at least $(m-1)/m$. If this interval is shorter than one copy, its projection onto the original interval has cost at least $(m-1)/m$, so the complement of the projection costs at most $1/m$. We give each agent a subinterval of this complement. If $t_j$ is the right endpoint of the $j$th virtual piece from the left, the running maxima of $j-t_j$, clipped at one, determine these subintervals, which are disjoint and cover the interval. Since whole copies have known cost, each virtual prefix query is answered by at most one physical prefix query of the same type.

\paragraph{Approximate proportionality for the cake.} Agents join small groups one at a time. The slack in the promised share lets a waiting agent locate a suitable interval by binary search, using only her own evaluations. If a current member of the group values the interval too little, the newcomer takes her place, and only the displaced agent has to search again.

\paragraph{Approximate proportionality for burnt cake.} The protocol for the cake does not adapt: a waiting agent needs an interval that costs her at most its threshold, which is guaranteed only if the thresholds sum to at least one, and they do not while few agents have been placed. Instead, a phase reserves a few agents and routes the others down a recursive partition of its interval. At each split, the routed agents are divided between the two sides so that the cost per routed agent grows by a factor of at most $h/(h-1)$, where $h$ is the number of routed agents in the cell. Each split is at a weighted median of the reserved agents' halving marks, so their total cost of a cell decreases by a factor of $3/4$ at each level. After $O(\log n)$ levels, a reserved agent can take any cell that still contains many routed agents, and the routed agents there receive nothing. The phase sizes decrease polynomially, so the accumulated factor is at most $1+\varepsilon$.

\paragraph{Similar measures.} We first construct a provisional division in which the total slack of the similar agents covers their total shortfall, and then redistribute pieces among them using linearly many additional queries; this step can produce disconnected pieces. At each recursive split, we look for a point at which the median deviation of the similar agents from their target shares is small compared with their average absolute deviation. The search consults a sample of similar agents whose size doubles from one stage to the next. For a sample of $s$ similar agents, the zero of the sample median is within $2KD/s$ of the zero of the full median, where $D$ is the total absolute deviation at the latter point. Hence, for fixed $K$, a constant number of bisections per stage maintains the required accuracy, and since the sample sizes sum to $O(k)$ at a node with $k$ agents, the search uses $O(k)$ evaluations. Each arbitrary agent goes to a side that preserves her guarantee. When too many agents at a node are arbitrary, we divide its interval by the divide-and-conquer protocol of \citet{EvP84} instead. If $K$ is unknown, we run the protocol with the guesses $2,4,16,256,\ldots$ and accept the first output that passes verification. For burnt cake, gains in value become savings in cost, and the search coordinate is measured from the right end of the interval.

\paragraph{Lower bounds.} Our lower bound for similar measures adapts the value-tree adversary of \citet{EP11}, who extended the lower bound of \citet{WS07} to protocols that may give an agent several intervals. At every node of an agent's tree, one child is special: its density is slightly higher than its siblings' for the cake and slightly lower for burnt cake. Weak biases keep all densities close to one. For the cake, an upper bound on the densities forces every proportional piece to have length at least about $1/n$. For burnt cake, a lower bound on the densities forces every proportional piece to have length at most about $1/n$, and completeness takes the place of disjointness. In both cases, a packing argument that uses both upper and lower bounds on the lengths of allocated pieces makes the final bound independent of the bias. This requires modifying the valuation construction and the accounting rather than applying their theorem directly. The argument requires interior boundaries at cut points. The endpoint argument of the companion paper \citep{RPC26} removes this requirement for \Cref{thm:near-uniform-lower}, because it preserves similarity. A binary version of the adversary with constant biases gives the lower bound for $(1+\varepsilon)$-proportional burnt cake.

\paragraph{Randomization.} We find each dividing mark of the balanced divide-and-conquer recursion by randomized selection, which uses $O(n)$ cuts in expectation over the whole recursion. A tail bound shows that more than a fixed linear number of cuts is needed only with probability $e^{-\Omega(n)}$. In that event we discard the run and apply Late--Early completion, whose quadratic number of evaluations then contributes $o(1)$ to the expectation. \Cref{lem:copies} transfers the protocol to burnt cake.

\subsection{Our contributions}

\Cref{sec:unrestricted} reuses the following components of the Late--Early algorithm of \citet{AIMP26}: generalized instances in which some agents need a full share and the others need only a share of the remaining value to the right of a separator, which satisfy their subsistence condition; the marks $y_{i,j}$ and the orders they induce; the doubling search from both ends of the index range for an index at which an agent moves from late to early; the construction of two smaller instances from four sets of agents, together with its analysis; and the treatment of valuations that vanish on intervals by fixing marks consistently when they are first needed, which our comparison rule and prefix allocation follow. The new ingredient is the batch selection in \Cref{lem:unrestricted-transition}. It guarantees that both sides of a split receive at least $b$ agents at a cost of $O(b)$ cuts, and the remaining agents are compared with the batch's marks by binary search. This is what allows a stage to divide many agents at once, and it yields \Cref{thm:unrestricted}. Our other results use their algorithm only through the protocol of \Cref{sec:unrestricted}.

For burnt cake, \Cref{lem:copies} is new. It uses an idea similar to the duality of \citet{GHLT23} for indivisible items, under which a chore corresponds to a good with $n-1$ copies, each agent receives at most one copy, and the agent who receives no copy holds the chore. The new steps are the projection of connected virtual pieces onto connected physical pieces and the simulation of queries. \citet{FH18} simulate queries in the opposite direction: to prove their lower bound, they answer queries to a dual valuation, which exchanges the roles of cut and evaluation queries. To remove the restriction on the output from our lower bounds, we use the endpoint argument of the companion paper \citep{RPC26}; for \Cref{thm:near-uniform-lower}, the new observation is that this argument preserves similarity. \Cref{prop:approx-burnt-lower} extends the proof of \citet{FH18} from exact to $(1+\varepsilon)$-proportionality, and we give a self-contained proof.

\subsection{Related work}\label{sec:related}

\paragraph{Query complexity of proportionality.} We work in the query model of \citet{RW98}, as formalized by \citet{WS07}. The Last Diminisher protocol of Banach and Knaster, described by Steinhaus in 1948, uses $O(n^2)$ cuts \citep{WS07}, and the divide-and-conquer protocol of \citet{EvP84} uses $O(n\log n)$ cuts. \citet{EvP84} conjectured that no fair deterministic protocol uses $O(n)$ cuts, and \citet{RW98} wagered against any substantial improvement on $n\log n$, as quoted by \citet{WS07}. \citet{AIMP26} refuted this conjecture. \citet{WS07} proved that every deterministic protocol that gives each agent a single interval needs $\Omega(n\log n)$ queries, and \citet{EP11} extended this bound to protocols that may give an agent several intervals, provided that every endpoint of a piece is an endpoint of a cut, even if every agent need only receive a constant fraction of her proportional share. \citet{CF20} removed the restriction on the endpoints in a lower bound for unequal shares, which gives $\Omega(n\log n)$ for equal shares.

\paragraph{Randomized protocols.} \citet{WS07} asked whether the number of evaluations of the randomized protocol of \citet{EvP84} can be decreased, and whether their lower bound extends to randomized protocols. For divisions that give each agent a single interval, \citet{APT26} proved that randomized protocols need $\Omega(n\log n)$ queries in expectation in the restricted model of \citet{WS07}, and the companion paper \citep{RPC26} extends this bound to the Robertson--Webb model and to burnt cake. For divisions that may be disconnected, \citet{AIMP26} asked for the optimal expected number of queries, and the companion paper \citep{RPC26} gives a protocol with $O(n)$ queries in expectation.

\paragraph{Burnt cake.} Proportional burnt cake cutting is also called proportional chore division. \citet{FH18} observe that the protocol of \citet{EvP84} uses $O(n\log n)$ queries for this problem, which holds once agents are sent to the opposite side of each cut \citep{RPC26}. They prove a matching lower bound for deterministic protocols that return $O(q)$ intervals after $q$ queries, and the companion paper \citep{RPC26} removes this assumption and gives a randomized protocol with $O(n)$ queries in expectation. We are not aware of earlier deterministic protocols for burnt cake that use $o(n\log n)$ cuts.

\paragraph{Cut points in the final division.} A separate line of work bounds the number of cut points in the final division rather than the number of queries. For proportional division with unequal entitlements, \citet{Seg19} showed that $2n-2$ cuts can be necessary and that $O(n\log n)$ cuts suffice, and \citet{CNS20} showed that $3n-4$ cuts suffice. For divisions that are envy-free with respect to both the agents' valuations and a common market valuation, \citet{BELS25} showed that $2n-2$ cuts can be necessary and that $n(n-1)$ cuts suffice. For equal-length proportional divisions, in which every piece has length $1/n$, \citet{KRS26} showed that $2n-2$ cut points always suffice and are sometimes necessary, and that no deterministic Robertson--Webb protocol always outputs such a division after finitely many queries, even for two agents with identical valuations. These bounds measure the fragmentation of the output. Our cut-query complexity instead counts every cut query, including those whose replies are discarded; a complete connected division has at most $n-1$ interior boundaries, however many queries are needed to find it.

\section{Model}\label{sec:model}

\paragraph{Cake and measures.}
The cake is $[0,1]$, and there are $n\ge2$ agents. For the cake, agent $i$ has a \emph{valuation} $v_i$, and for burnt cake she has a \emph{cost measure} $c_i$. In both cases this is a nonnegative nonatomic Borel probability measure on $[0,1]$, and a \emph{profile} lists the measures of all agents. When a statement applies to both problems, we write $\mu_i$ for $v_i$ or $c_i$. Nonatomicity gives every point measure zero, and every number between zero and $\mu_i([x,1])$ is the measure of some interval $[x,y]$. Write $F_i(x)=\mu_i([0,x])$. A measurable function $f_i$ is a \emph{density} of $\mu_i$ if $\mu_i(S)=\int_Sf_i(x)\,dx$ for every measurable set $S$. A measure is \emph{hungry} if it assigns positive measure to every interval of positive length. We use half-open intervals, so that shared endpoints are assigned only once. For a real number $t$, we write $t_+=\max\{t,0\}$. Unless a base is specified, logarithms are natural.

\paragraph{Divisions.}
A \emph{division} $A=(A_1,\ldots,A_n)$ gives each agent $i$ a \emph{piece} $A_i$, which is a finite union of intervals, possibly empty, and distinct pieces are disjoint. The division is \emph{complete} if its pieces cover $[0,1]$ and \emph{connected} if each agent receives at most one interval. For $0<\rho\le1$, a division of the cake is \emph{$\rho$-proportional} if $v_i(A_i)\ge\rho/n$ for every agent $i$. For $\rho\ge1$, a division of the burnt cake is \emph{$\rho$-proportional} if it is complete and $c_i(A_i)\le\rho/n$ for every agent $i$. In both cases, a division is \emph{proportional} if it is $1$-proportional. An \emph{interior boundary} of a division is an endpoint of one of its intervals that lies in $(0,1)$. Every interior boundary of a division returned by our protocols is a cut point, as defined next.

\paragraph{Queries.}
An \emph{evaluation query} asks an agent for her measure of an interval $[x,y]$. A \emph{cut query} gives an agent a point $x$ and an amount $t$ that is at most her measure of $[x,1]$, and asks for a point $y\ge x$ such that $[x,y]$ has measure $t$; we call $y$ a \emph{cut point}. We count individual queries of these two types, as in the Robertson--Webb model \citep{RW98,WS07}, and computation on the answers is free. A protocol is \emph{deterministic} if each query and the output are determined by the answers to earlier queries, and \emph{randomized} if it may also draw independent uniform real numbers. Agents answer truthfully \citep{WS07}. When several points answer a cut query, the agent may choose among them by any measurable rule based on the history; \citet{WS07} instead require the leftmost such point, whereas \citet{RW98} allow any of them. Query bounds hold in the worst case over profiles and over the agents' rules for answering cut queries, and they include queries whose answers are discarded. For randomized protocols, bounds stated in expectation are over the protocol's random choices. Our protocols use only \emph{prefix} queries, as in \citet{WS07}: cut queries from $x=0$, and evaluation queries of intervals $[0,x]$ where $x$ is $0$, $1$, or a cut point. Measures of intervals between such points are obtained by subtraction.

\paragraph{Similar agents and constants.}
The following notion is used in \Cref{sec:similar}.

\begin{definition}[Similar measures]\label{def:similar}
A set $\mathcal G$ of agents is \emph{$K$-similar}, for $K\ge1$, if $\mu_i(S)\le K\mu_j(S)$ for every $i,j\in\mathcal G$ and every measurable set $S$. Equivalently, the measures are mutually absolutely continuous and their pairwise Radon--Nikodym derivatives lie in $[1/K,K]$ almost everywhere.
\end{definition}

Unless stated otherwise, when we say that all but $b$ agents are $K$-similar, the protocol is given $K$ and the set of the $n-b$ similar agents. The other $b$ agents are \emph{arbitrary agents}, and no relation involving their measures is assumed. Constants implied by asymptotic notation are absolute, except that they may depend on parameters declared fixed, on parameters listed in a subscript, and on the constants in asymptotic hypotheses such as $b=O(n/\log n)$.

\paragraph{Subproblems.}
We repeatedly solve a proportional problem on an interval $J$ with left endpoint $u$ for $k$ agents whose prefix measures at both endpoints of $J$ are known. For each agent with $\mu_i(J)>0$, use the normalized restriction $\nu_i(S)=\mu_i(S\cap J)/\mu_i(J)$. A local prefix target $\alpha$ translates into the global target $F_i(u)+\alpha\mu_i(J)$. If $0<\alpha<1$, every valid reply lies inside $J$; targets $0$ and $1$ use its existing endpoints. Local evaluation queries use the same global marks. For the cake, agents assigning zero value to $J$ may initially receive empty pieces. If $k'\ge1$ agents assign positive value to $J$, proportionality among them gives each of them at least $v_i(J)/k'\ge v_i(J)/k$. If $k'=0$, give $J$ to the agent with the smallest index and empty pieces to the others; this uses no queries. For burnt cake, if some agent assigns zero cost to $J$, give $J$ to the first such agent and empty pieces to the others; this uses no queries. Otherwise every agent has positive cost for $J$, and proportionality for the normalized restrictions gives each agent cost at most $c_i(J)/k$. Thus such a completion is complete, never gives an agent value less than $v_i(J)/k$ for the cake, and never gives an agent cost more than $c_i(J)/k$ for burnt cake.

\section{From cake to burnt cake}\label{sec:copies}

The following lemma converts protocols for the cake into protocols for burnt cake. We apply it both to the whole cake and to subintervals whose endpoint measures are known, as in the subproblems of \Cref{sec:model}.

\begin{lemma}[From cake to burnt cake]\label{lem:copies}
Let $\Pi$ be a deterministic or randomized protocol for the cake that uses only prefix queries and, on every profile of $m\ge2$ agents, returns a complete, proportional, and connected division. Let $J$ be an interval, and consider $m\ge1$ agents whose prefix costs at both endpoints of $J$ are known. Then there is a protocol that returns a complete division of $J$ giving each agent $i$ at most one interval $A_i$, with $c_i(A_i)\le c_i(J)/m$. It either makes no queries or runs $\Pi$, with the random choices of $\Pi$, on a profile of $m$ agents determined by the cost measures, and it answers each query of $\Pi$ by at most one prefix query of the same type. If every interior boundary of every division returned by $\Pi$ is a cut point, then every endpoint of the returned intervals that lies in the interior of $J$ is a cut point. If $\Pi$ is only required to succeed on profiles of hungry valuations, the same conclusions hold whenever every agent assigns positive cost to every subinterval of $J$ of positive length.
\end{lemma}

\begin{proof}
If $m=1$, give $J$ to the agent. If some agent has $c_i(J)=0$, give $J$ to the first such agent and empty pieces to the others. Neither case uses queries. Otherwise $m\ge2$ and every agent has positive cost for $J=[u,e]$, so $u<e$. Let $\pi(x)=u+x(e-u)$ for $x\in[0,1]$.

\paragraph{The virtual cake.} Identify the cake of $\Pi$, after rescaling, with $[0,m-1]$, and view it as $m-1$ consecutive copies of $J$: for an integer $0\le j\le m-2$ and $0\le x\le1$, the virtual point $j+x$ is a copy of $\pi(x)$. Extend the copies periodically by letting $\operatorname{pr}(\tilde x)=\pi(\tilde x-\lfloor\tilde x\rfloor)$ for every real number $\tilde x$. Agent $i$'s virtual valuation $\tilde v_i$ is the measure on $[0,m-1]$ with
\[
\tilde v_i([0,j+x])=\frac{1}{m-1}\Bigl(j+\frac{c_i([u,\pi(x)])}{c_i(J)}\Bigr).
\]
It is a nonatomic probability measure, and it is hungry under the hypothesis of the last assertion. For every interval $S\subseteq[0,m-1]$ of length at most one, the map $\operatorname{pr}$ is injective on $S$ except possibly at its endpoints, so $(m-1)c_i(J)\,\tilde v_i(S)=c_i(\operatorname{pr}(S))$.

A virtual prefix evaluation at $j+x$ is answered by the physical prefix evaluation at $\pi(x)$, since $c_i([u,\pi(x)])=F_i(\pi(x))-F_i(u)$ and both $F_i(u)$ and $c_i(J)$ are known; at the copy boundaries it needs no query. A virtual prefix cut with target $\theta$ is answered as follows. If $(m-1)\theta$ is an integer, return the copy boundary $(m-1)\theta$, which is a valid reply. Otherwise let $j=\lfloor(m-1)\theta\rfloor$, and ask agent $i$ for a prefix cut with target $F_i(u)+((m-1)\theta-j)c_i(J)$. This target lies strictly between $F_i(u)$ and $F_i(e)$, so every valid reply $y$ lies in $J$, and $j+\pi^{-1}(y)$ is a valid virtual reply. The agent's rule for choosing among valid replies therefore induces such a rule for the virtual agent. Hence $\Pi$, run on the virtual profile with its own random choices, returns a complete, proportional, and connected division of the virtual cake, and each of its queries is answered by at most one physical prefix query of the same type.

\paragraph{The physical division.} Let the virtual pieces be $[t_{j-1},t_j]$ for $j=1,\ldots,m$, from left to right, with $t_0=0$ and $t_m=m-1$, and let $a_j$ be the owner of the $j$th piece. Every virtual piece has positive value to its owner, so $t_0<t_1<\cdots<t_m$. Put $y_j=j-t_j$ and $b_j=\min\{1,\max_{0\le l\le j}y_l\}$ for $0\le j\le m$. Since $y_0=0$ and $y_m=1$, we have $0=b_0\le b_1\le\cdots\le b_m=1$. Give agent $a_j$ the interval $A_{a_j}=\pi([1-b_j,1-b_{j-1}])$, which is empty if $b_j=b_{j-1}$. These intervals partition $J$, and each agent receives one of them. \Cref{fig:copies} shows an example.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4cm,y=.62cm,font=\small]
\node[anchor=east] at (-.05,1.5) {Virtual cake};
\draw[fill=MidnightBlue!9] (0,1.2) rectangle (.6,1.8); \node at (.3,1.5) {$1$};
\draw[fill=MidnightBlue!22] (.6,1.2) rectangle (1.3,1.8); \node at (.95,1.5) {$2$};
\draw[fill=MidnightBlue!40] (1.3,1.2) rectangle (2,1.8); \node at (1.65,1.5) {$3$};
\draw[densely dashed] (1,1.02)--(1,1.98);
\foreach \x/\l in {0/0,.6/0.6,1/1,1.3/1.3,2/2}{\node[below] at (\x,1.2) {$\l$};}
\node[anchor=east] at (-.05,0) {Physical division};
\draw[fill=MidnightBlue!40] (0,-.3) rectangle (.3,.3); \node at (.15,0) {$3$};
\draw[fill=MidnightBlue!22] (.3,-.3) rectangle (.6,.3); \node at (.45,0) {$2$};
\draw[fill=MidnightBlue!9] (.6,-.3) rectangle (1,.3); \node at (.8,0) {$1$};
\foreach \x/\l in {0/0,.3/0.3,.6/0.6,1/1}{\node[below] at (\x,-.3) {$\l$};}
\end{tikzpicture}
\caption{The construction for $J=[0,1]$ and $m=3$ agents, whose virtual pieces on two copies of $J$ are $[0,0.6]$, $[0.6,1.3]$, and $[1.3,2]$. The projections of these pieces onto $J$ are $[0,0.6]$, $[0.6,1]\cup[0,0.3]$, and $[0.3,1]$. Here $y_1=0.4$, $y_2=0.7$, and $y_3=1$, and each agent receives the complement of her projection. In general, an agent receives a subinterval of this complement, and an agent whose virtual piece has length at least one receives nothing.}\label{fig:copies}
\end{figure}

Suppose that $b_j>b_{j-1}$. Then $b_{j-1}<1$, so $b_{j-1}=\max_{l<j}y_l\ge y_{j-1}$, while $b_j\le y_j$. Hence $y_{j-1}<y_j$, which means $t_j-t_{j-1}<1$, and $[1-b_j,1-b_{j-1}]\subseteq[1-y_j,1-y_{j-1}]$. Since $1-y_j=t_j-(j-1)$ and $1-y_{j-1}=t_{j-1}+1-(j-1)$, the last interval is the translate of $[t_j,t_{j-1}+1]$ by $-(j-1)$. Therefore $A_{a_j}\subseteq\operatorname{pr}([t_j,t_{j-1}+1])$, up to an endpoint. The intervals $[t_{j-1},t_j]$ and $[t_j,t_{j-1}+1]$ together form an interval of length one, so their projections cover $J$ and overlap in finitely many points. The virtual piece $[t_{j-1},t_j]$ has length less than one and value at least $1/m$ to agent $a_j$, so its projection costs her at least $(m-1)c_{a_j}(J)/m$. Hence $c_{a_j}(A_{a_j})\le c_{a_j}(J)/m$. If $b_j=b_{j-1}$, agent $a_j$ receives the empty piece.

Finally, an endpoint of the returned intervals in the interior of $J$ has the form $\pi(1-b_j)$ with $0<b_j<1$. Then $b_j=y_l$ for some $l\le j$, so $t_l=(l-1)+(1-b_j)$ is not an integer and $\pi(1-b_j)=\operatorname{pr}(t_l)$. The point $t_l$ is an interior boundary of the virtual division. If it is a cut point, it was returned by a virtual cut answered by a physical cut with reply $y=\operatorname{pr}(t_l)$, so $\pi(1-b_j)$ is a cut point.
\end{proof}

Applied to the whole cake with all agents in $T$ and separator $1$, Late--Early completion, which follows the algorithm of \citet{AIMP26}, returns complete, proportional, and connected divisions using $O(n)$ cuts, $O(n^2)$ evaluations, and only prefix queries (\Cref{lem:late-early}). Its interior boundaries are cut points. \Cref{lem:copies} turns it into a deterministic protocol for burnt cake with the same bounds.
\section{A deterministic tradeoff for exact proportionality}\label{sec:unrestricted}

We derive \Cref{thm:unrestricted} from the following tradeoff between cuts and evaluations, which we also use in \Cref{sec:approximate}.

\begin{proposition}[Cut--evaluation tradeoff]\label{prop:tradeoff}
For every integer $d\ge1$, there exist deterministic protocols in the Robertson--Webb model that return complete, proportional, and connected divisions of the cake and of the burnt cake using $O(dn)$ cuts and $O(d\,n^{1+1/d}\log^{1-1/d}n)$ evaluations.
\end{proposition}

\exacttradeoff*

The protocol of \Cref{prop:tradeoff} for the cake divides the work into $d-1$ stages followed by Late--Early completion of every remaining group. Within a stage we keep dividing groups until they are small enough for the next stage. We can afford to ask many agents for marks when a single division separates many agents. Once a group is small, Late--Early completion finishes it, even though its number of evaluations is quadratic in the group size. We first describe the instances and the rule for dividing a group (\Cref{sec:two-groups}), then Late--Early completion (\Cref{sec:late-early}), and finally the group sizes that balance these costs (\Cref{sec:group-sizes}).

\subsection{Dividing an interval into two groups}\label{sec:two-groups}

\paragraph{Recursive instances.}
Throughout this section, $n$ is the number of agents in the original instance; every allocated agent must receive value at least $1/n$. A recursive instance consists of an interval $[c,e]$, a set of $k$ agents partitioned into a nonempty set $T$ and a possibly empty set $U$, and a known point $w\in[c,e]$. The invariant is
\begin{equation}\label{eq:unrestricted-invariant}
\begin{aligned}
v_t([c,e])&\ge \frac{k}{n},&
v_t([c,w])&\ge \frac1n &&(t\in T),\\
v_u([w,e])&\ge \frac{k-1}{n} &&&&(u\in U).
\end{aligned}
\end{equation}
The agents in $T$ have enough total value for an ordinary proportional subproblem. The agents in $U$ may have only $(k-1)/n$, but all of that value remains to the right of $w$. Initially $[c,e]=[0,1]$, all agents belong to $T$, $U$ is empty, and $w=1$. If $k=1$, the sole agent belongs to $T$ and receives the entire interval. \Cref{eq:unrestricted-invariant} is the subsistence condition of \citet{AIMP26}, with separator $w$.

\paragraph{Marks and ranks.} For $1\le j\le k-1$, let $y_{i,j}$ be a point satisfying $v_i([y_{i,j},e])=(k-j)/n$. Such a point exists for every agent of the instance, including agents in $U$. Order these points by coordinate and then by agent index, and let $\operatorname{rank}_j(i)$ denote the resulting rank of agent $i$; we call $j$ the \emph{index}. Since the points need not be unique, the ranks depend on which points are chosen; the next paragraph fixes these choices. Only a few of the points will be obtained by cut queries.

\paragraph{Comparisons.} At a fixed index, retain every queried point and order equal points by agent index. For an agent whose point at this index has not been queried, evaluate her cumulative value at the sorted distinct queried coordinates, using binary search to locate the first coordinate at which her target is reached. If equality holds, choose that coordinate as her point for the purposes of the comparisons. If the target is crossed strictly between consecutive coordinates, continuity gives a valid point in the intervening interval; its exact location is unnecessary. The same argument applies before the first or after the last queried coordinate. Thus all comparisons correspond to simultaneous choices of valid points, and equal coordinates are ordered consistently by agent index. We retain the same choices whenever an index is revisited. No unqueried point becomes a division boundary.

\paragraph{Cost of a query.} A requested point $y_{i,j}$ requires one prefix cut once $v_i([0,e])$ is known: its target is $v_i([0,e])-(k-j)/n$. Clamping the returned point to $[c,e]$, if necessary, preserves this target. The resulting point is either the returned cut point or an already known endpoint. Similarly, a point of value $1/n$ from $c$ is obtained by a prefix cut with target $v_i([0,c])+1/n$. Thus each cut below is a single prefix cut query. Values at the current endpoints require $O(k)$ evaluations per recursive step, which are included in the bounds below.

\paragraph{Prefix division.} The following operation allocates one agent and leaves an instance with $U=\varnothing$. Query a point $x_t$ with $v_t([c,x_t])=1/n$ for each $t\in T$, and put $a=\min\{w,\min_{t\in T}x_t\}$. If $a=x_t$ for some $t\in T$, allocate $[c,a]$ to the agent with the smallest index among them. Otherwise $a=w<x_t$ for every $t\in T$. In this case \Cref{eq:unrestricted-invariant} and monotonicity imply $v_t([c,w])=1/n$, and the agent of $T$ with the smallest index receives $[c,w]$. Every remaining agent of $T$ loses at most $1/n$, and every agent of $U$ retains at least $(k-1)/n$ because $a\le w$. All $k-1$ remaining agents can therefore be put in $T$, with interval $[a,e]$ and separator $e$. This operation, which we call \emph{prefix allocation}, uses $|T|$ cuts and $O(k)$ evaluations. The minimum with $w$ is needed when a cut query returns a point farther along an interval of zero value.

\paragraph{Splitting an instance.} The next lemma divides an instance into two instances with at least $b$ agents each.

\begin{lemma}\label{lem:unrestricted-transition}
Suppose a recursive instance satisfying \Cref{eq:unrestricted-invariant} has $|T|\ge2b+1$, where $b\ge1$ is an integer. One can divide its interval into two adjacent intervals and partition its agents into corresponding groups of sizes $j$ and $k-j$, where $b\le j<k-b$, so that both resulting instances satisfy \Cref{eq:unrestricted-invariant}. If $s=\min\{j,k-j\}$, this uses at most $3b+6\log_2(s+1)+18$ cuts and $O(k\log(b+1)+k\log(s+1))$ evaluations.
\end{lemma}

\begin{proof}
We first find adjacent indices $j,j+1$ and two agents $p,q\in T$ such that
\begin{equation}\label{eq:unrestricted-ranks}
\begin{gathered}
\operatorname{rank}_j(p)>j,\qquad
\operatorname{rank}_j(q)<\operatorname{rank}_j(p),\\
\operatorname{rank}_{j+1}(p),\operatorname{rank}_{j+1}(q)\le j+1.
\end{gathered}
\end{equation}
We then use these inequalities to construct the two subproblems.

Select the $2b+1$ agents of $T$ with the smallest indices; we call them the \emph{batch}, and $b$ the \emph{batch size}. Query their points at index $k-b$ and retain the first $b+1$ of these agents in that order. Each retained agent has rank at most $k-b$ among all $k$ agents, since at least $b$ of the queried agents follow her. Query the retained agents' points at index $b$, and choose the last of them as $p$. At least $b$ retained agents precede $p$, so $\operatorname{rank}_b(p)>b$. Let $q$ be the retained agent other than $p$ with the smallest index.

A \emph{test} at index $h$ asks whether both $p$ and $q$ have rank at most $h$ at index $h$. The test is negative at $h=b$ and positive at $h=k-b$. We use the doubling search of \citet{AIMP26}, started from both of these indices. At distances $t=1,2,4,\ldots$ from the two original endpoints $b$ and $k-b$, test the indices $b+t$ and $k-b-t$ while they are in order. If either answer differs from the answer at its endpoint, bisect the corresponding interval between opposite answers, keeping one index with each answer. If the two test indices would cross, bisect the last remaining interval between opposite answers. Stop at adjacent indices $j,j+1$ with a negative answer at $j$ and a positive answer at $j+1$. This procedure does not require the answers to be monotone in $h$. Rename the later of the two agents at index $j$ as $p$. The negative answer ensures that this agent has rank greater than $j$, and the other agent precedes her. Thus \Cref{eq:unrestricted-ranks} holds. Moreover, $b\le j<k-b$, so both $j$ and $k-j$ are at least $b$. Let $s=\min\{j,k-j\}$. The last distance $t$ is at most $2(s+1)$ because each earlier round moved both endpoints inward, and the final interval to bisect has length at most $2t$. Thus at most $3\log_2(s+1)+8$ tests suffice, counting two per round and those of the bisection.

The construction of the two instances from $p$, $q$, and $j$ is that of \citet{AIMP26}, and the following argument follows their analysis. We include it because their analysis is stated for the recursive calls of their algorithm, whose choice of $p$ and $q$ differs from ours. Partition the agents other than $p$ into four sets according to their positions relative to $p$ at these two indices. Let $L$ consist of those preceding $p$ at both indices, and $R$ of those following $p$ at both. Let $O$ consist of those preceding $p$ at index $j$ and following her at index $j+1$, and let $I$ consist of those following $p$ at index $j$ and preceding her at index $j+1$. \Cref{fig:two-ranks} illustrates all four possibilities. The rank inequalities give $|L|+|O|\ge j$ and $|L|+|I|\le j$. Form a left group of exactly $j$ agents by including $L\cup\{q\}$ and filling the remaining places from $O\setminus\{q\}$. To see that this is possible, note first that $q\in L\cup O$. If $|L|<j$, then $|L\cup\{q\}|\le j$. If $|L|=j$, then $p$ has rank exactly $j+1$ at the second index; since $q$ also has rank at most $j+1$, she must precede $p$ there and hence belong to $L$. There are enough agents to fill the left group because $|L|+|O|\ge j$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.10cm,y=.64cm,font=\small]
\node[anchor=east] at (-.2,1) {Index $2$};
\node[anchor=east] at (-.2,0) {Index $3$};
\foreach \x/\z in {0/q,1/u_1,2/u_2,4/x,5/z}{\node at (\x,1) {$\z$};}
\foreach \x/\z in {0/q,1/x,3/u_1,4/u_2,5/z}{\node at (\x,0) {$\z$};}
\foreach \x/\y in {3/1,2/0}{\node[draw=MidnightBlue,fill=MidnightBlue!9,rounded corners=2pt,inner sep=2pt] at (\x,\y) {$p$};}
\draw[->] (-.25,1.55)--(5.25,1.55) node[midway,above]{order of marks from left to right};
\end{tikzpicture}
\caption{Six agents' marks at consecutive indices. Agent $q$ precedes $p$ in both rows and $z$ follows her in both. Agents $u_1$ and $u_2$ move from before $p$ to after her, while $x$ moves from after $p$ to before her. To fill the two places on the left, take $q$ and either $u_1$ or $u_2$. On the right, $p$ and $x$ both have a full share between $p$'s two marks.}\label{fig:two-ranks}
\end{figure}

Let $a=y_{p,j}$ and $a'=y_{p,j+1}$. Since the two suffix targets differ by $1/n$, $a<a'$. Give the left group the interval $[c,a]$, retain its original memberships in $T$ and $U$, and use separator $\min\{w,a\}$. Its set $T$ is nonempty because it contains $q$. Every left agent precedes $p$ at index $j$, and therefore $v_i([a,e])\le(k-j)/n$. For a left agent in $T$, subtracting this inequality from her old total-value bound gives $v_i([c,a])\ge j/n$. Her prefix-value condition at $\min\{w,a\}$ follows from the old condition if $w\le a$, and from this new total-value bound if $a<w$. For a left agent in $U$ with $w\le a$, subtraction from $v_i([w,e])\ge(k-1)/n$ gives $v_i([w,a])\ge(j-1)/n$. If $a<w$ and a left agent belonged to $U$, the inequalities $v_i([a,e])\le(k-j)/n$ and $v_i([w,e])\ge(k-1)/n$ would imply $j\le1$. But when $j=1$, the left group consists only of $q\in T$. Thus this last case cannot occur. The left instance satisfies the invariant.

Give the remaining $k-j$ agents the interval $[a,e]$. Its new set $T$ is $I\cup\{p\}$, its new set $U$ contains all other agents in the right group, and its separator is $a'$. Each agent in the new set $T$ has her point at index $j$ at or to the right of $a$, and her point at index $j+1$ at or to the left of $a'$. Hence $v_i([a,e])\ge(k-j)/n$ and $v_i([a',e])\le(k-j-1)/n$, which imply $v_i([a,a'])\ge1/n$. Every agent in the new set $U$ follows $p$ at index $j+1$, so her value for $[a',e]$ is at least $(k-j-1)/n$. The right instance also satisfies the invariant.

It remains to count queries; all rankings are implemented by the comparisons described above. The setup queries $2b+1$ points at index $k-b$ and $b+1$ points at index $b$, which takes $3b+2$ cuts. At each of these two indices there are $O(b)$ queried points, so classifying all agents there costs $O(k\log(b+1))$ evaluations. Each test needs only the points of $p$ and $q$, so it costs two cuts and $O(k)$ evaluations. These classifications determine the ranks of $p$ and $q$ and, at the final two indices, all four sets used above. The tests therefore use at most $6\log_2(s+1)+16$ cuts and $O(k\log(s+1))$ evaluations. Finally, the endpoint values of the two new instances take $O(k)$ evaluations.
\end{proof}

\subsection{Late--Early completion}\label{sec:late-early}

We finish small groups by the following procedure, which follows the Late--Early algorithm of \citet{AIMP26}. It differs in the choice of $p$ and $q$, which comes from \Cref{lem:unrestricted-transition} with $b=1$ and leaves prefix allocation as the only special case. Given an instance satisfying \Cref{eq:unrestricted-invariant}, if $k=1$, give the interval to the sole agent. If $k\ge3$ and $|T|\ge3$, apply \Cref{lem:unrestricted-transition} with $b=1$ and recurse on both resulting instances. Otherwise apply prefix allocation, which leaves an instance of $k-1$ agents satisfying \Cref{eq:unrestricted-invariant}, and recurse. We call this procedure \emph{Late--Early completion}. Its analysis uses the following bound for binary trees.

\begin{lemma}\label{lem:tree-sum}
Consider a binary tree with $k\ge1$ leaves in which every internal node has two children. For an internal node, let $s$ be the number of leaves below its child with fewer leaves. Then the sum of $\log_2(s+1)$ over all internal nodes is at most $2(k-1)-\log_2k$.
\end{lemma}

\begin{proof}
We use induction on $k$. For a single leaf, both sides are zero. At a root whose two subtrees have $1\le p\le q$ leaves, the induction hypothesis bounds the sum by $2(p-1)-\log_2p+2(q-1)-\log_2q+\log_2(p+1)$. This is at most $2(p+q-1)-\log_2(p+q)$ if and only if $(p+1)(p+q)\le4pq$. The last inequality holds at $q=p$ because $p\ge1$, and it persists as $q$ increases because $4p\ge p+1$.
\end{proof}

\begin{lemma}\label{lem:late-early}
On any $k$-agent instance satisfying \Cref{eq:unrestricted-invariant}, Late--Early completion partitions $[c,e]$ into $k$ intervals, one for each agent, each worth at least $1/n$ to its recipient. It uses at most $33(k-1)$ cuts and $O(k^2)$ evaluations.
\end{lemma}

\begin{proof}
\Cref{lem:unrestricted-transition} and prefix allocation preserve \Cref{eq:unrestricted-invariant} and reduce the number of agents in each instance, so the procedure terminates, and a sole remaining agent belongs to $T$ and receives an interval worth at least $1/n$. Represent each prefix allocation as a split whose smaller child is the allocated agent. The resulting tree has $k$ leaves and $k-1$ internal nodes. By \Cref{lem:unrestricted-transition} with $b=1$, a split uses at most $21+6\log_2(s+1)$ cuts, and a prefix allocation uses $|T|\le2$ cuts. Summing over the internal nodes and applying \Cref{lem:tree-sum} gives at most $21(k-1)+12(k-1)$ cuts. For a split with children of sizes $p\le q$, \Cref{lem:unrestricted-transition} uses $O((p+q)\log(p+1))=O(pq)$ evaluations. Two agents are separated by at most one split, so these terms sum to $O(k^2)$. Each prefix allocation uses $O(k)$ evaluations, and there are fewer than $k$ of them.
\end{proof}

\subsection{Choosing the group sizes}\label{sec:group-sizes}

Suppose a stage reduces the largest group size from $MP$ to $P$. We require each split to put at least $P/16$ agents on each side. This serves two purposes. The final groups created by splitting have at least $P/16$ agents each, so the stage uses few splits. Also, an agent loses at least $P/16$ companions whenever her group splits, so she takes part in at most $O(M)$ splits.

\begin{proof}[Proof of \Cref{prop:tradeoff}]
Set $\ell=1+\log n$, $M=\max\{2,(n/\ell)^{1/d}\}$, and $B=\max\{16,M\ell\}$. There are $d-1$ stages with target sizes $BM^{d-2},BM^{d-3},\ldots,B$, in that order, which need not be integers. A stage with target size $P$ splits groups by \Cref{lem:unrestricted-transition} with the integer batch size $b=\lfloor P/8\rfloor$, as described in \Cref{alg:scale}.

\begin{algorithm}[ht]
\caption{Proportional division with prescribed stage sizes}\label{alg:scale}
\begin{algorithmic}[1]
\State Start with all $n$ agents on the whole cake.
\State Set $\ell=1+\log n$, $M=\max\{2,(n/\ell)^{1/d}\}$, and $B=\max\{16,M\ell\}$.
\For{$j=d-2,d-3,\ldots,0$}
  \State Set $P=BM^j$ and $b=\lfloor P/8\rfloor$.
  \While{some current group has more than $P$ agents}
    \State Choose the leftmost such group. If $|T|<2b+1$, apply prefix allocation to it.
    \State Apply \Cref{lem:unrestricted-transition} with batch size $b$ to the remaining group.
  \EndWhile
\EndFor
\State Apply Late--Early completion to each remaining group.
\end{algorithmic}
\end{algorithm}

The first stage, if any, starts with at most $BM^{d-1}$ agents because $M^d\ell\ge n$. Every later stage starts with at most $MP$ agents per group by the preceding stage's stopping rule. When a group of size $k>P$ needs a prefix allocation, $k-1\ge2b+1$ since $P\ge16$. Both new groups have size at least $b\ge P/16$, even in this case. Each split reduces group size. \Cref{lem:unrestricted-transition,lem:late-early} therefore give termination, completeness, connectedness, and the value guarantee for every agent.

To count cuts in one stage, form a binary tree for each starting group that splits. Each split is an internal node with its two new groups as children. If a prefix allocation allocates a singleton, record that agent at the node and keep the two new groups as its children. Every leaf of these trees has at least $P/16$ agents. Since leaves are disjoint, there are at most $16n/P$ leaves, and fewer internal nodes than leaves. Also $k\le MP\le P^2$, so by \Cref{lem:unrestricted-transition} a prefix allocation and a split cost $O(P+\log k)=O(P)$ cuts. The stage uses $O(n)$ cuts.

For evaluations, charge the $O(k\log k)$ cost at a node equally to its $k$ agents. Each pays $O(\log n)$. A continuing agent's group loses at least $P/16$ members at each split, and its initial size is at most $MP$. Each agent therefore pays at most $O(M\ell)$ in the stage, including the last step if she receives a prefix. In total the stages use $O(dn)$ cuts and $O(dnM\ell)$ evaluations. The final groups have sizes $k\le B$, by the stopping rule of the last stage or, if there are no stages, because $n\le M^d\ell\le B$, and their sizes sum to at most $n$. By \Cref{lem:late-early}, completing them adds $O(n)$ cuts and $O(nB)$ evaluations. Finally $B=O(M\ell)$ and $M\le2(n/\ell)^{1/d}$, since $n\ge \ell$. Substitution and $\ell=\Theta(\log n)$ give the stated bound, uniformly in $d$ since $0\le1-1/d<1$. This protocol uses only prefix queries, and every interior boundary of its divisions is a cut point. For burnt cake, apply \Cref{lem:copies} with $J=[0,1]$ to it; this preserves both bounds.
\end{proof}

\begin{proof}[Proof of \Cref{thm:unrestricted}]
By \Cref{prop:tradeoff}, for every integer $d\ge1$ there exist protocols for both problems that return complete, proportional, and connected divisions using $O(dn)$ cuts and $O(d\,n^{1+1/d}\log^{1-1/d}n)$ evaluations. We may assume $\delta<1$, since the protocol for $\delta=1/2$ also satisfies the bounds for every $\delta\ge1$. Take $d=\lceil2/\delta\rceil\le3/\delta$. Then $1/d\le\delta/2$ and $\log^{1-1/d}n\le\max\{1,\log n\}\le(2/\delta)n^{\delta/2}$, so these protocols use $O(n/\delta)$ cuts and $O(\delta^{-2}n^{1+\delta})$ evaluations. For fixed $\delta$, these are $O(n)$ and $O(n^{1+\delta})$.
\end{proof}

\section{Approximate proportionality with linearly many cuts}\label{sec:approximate}

\approxdivision*

We prove more precise bounds. For every $0<\varepsilon<1$, the protocols below use $O(n)$ cuts, with a constant that does not depend on $\varepsilon$. The protocol for the cake uses $O(\varepsilon^{-1}n\log n)$ evaluations, and the protocol for burnt cake uses $O(n\log n+n/\varepsilon)$ evaluations. The optimality claim in \Cref{thm:approximate} is proved in \Cref{sec:lower-approx}.

\subsection{The cake}\label{sec:approx-cake}

\Cref{alg:approximate} builds small groups before dividing their intervals among their members. An agent can join a group of $h$ people if all $h+1$ agents value the group's interval at least $(h+1)$ times the promised share. The difficulty is finding such a group without asking every agent to value every interval. The approximation gives us room to set aside one additional share in each interval. An agent looking for a group can therefore find an interval she values sufficiently by binary search. If one of its current members values it too little to share with an additional person, the new agent takes her place. Only the displaced agent has to search again.

\paragraph{Group sizes and thresholds.}
Let $s=(1-\varepsilon)/n$ be the promised share. Choose the even integer $q=2\lceil1/\varepsilon\rceil$, so $(1+2/q)(1-\varepsilon)\le1$. The current intervals partition the cake. A group with $h$ members occupies each interval $J$, and every member $i$ satisfies $v_i(J)\ge hs$. Initially the whole cake forms one interval with no members. As soon as a group reaches size $q$, we split it into two groups of $q/2$. A replacement leaves the size of a group unchanged.

Suppose that $t<n$ agents are in groups and that there are $b$ intervals. The threshold for adding one person to $J$ is $(h_J+1)s$, where $h_J$ is the size of its group. These thresholds sum to $(t+b)s$. Before the first split we have $b=1$ and $t+1\le n$. After that split every group has at least $q/2$ members, so $b\le2t/q$. In both cases $(t+b)s\le1$. Since each waiting agent values the whole cake at one, she values at least one interval at its threshold or higher.

\paragraph{Finding an interval.}
Given a consecutive list of intervals whose union the agent values at least at the sum of their thresholds, divide the list into two consecutive sublists whose lengths differ by at most one. Evaluate the union of the left sublist. If it meets its total threshold, keep the left sublist. Otherwise, additivity implies that the right sublist meets its total threshold, so keep that sublist. The endpoints of each union are existing marks. Starting with the whole cake, at most $\lceil\log_2 b\rceil$ steps and $O(1+\log b)$ prefix evaluations find a single qualifying interval and its value to the agent. \Cref{fig:interval-search} illustrates the search and the replacement rule.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.45cm,y=.62cm,font=\small]
\fill[MidnightBlue!9] (2,0) rectangle (4,1);
\fill[MidnightBlue!20] (2,0) rectangle (3,1);
\draw (0,0) rectangle (4,1);
\foreach \x in {1,2,3}{\draw (\x,0)--(\x,1);}
\foreach \x/\amount in {.5/2,1.5/3,2.5/11,3.5/4}{\node at (\x,.5) {$\amount s$};}
\draw (0,-.18)--(0,-.42)--(2,-.42)--(2,-.18);
\draw (2,-.18)--(2,-.42)--(4,-.42)--(4,-.18);
\node at (1,-.95) {value $5s<6s$};
\node at (3,-.95) {value $15s\ge6s$};
\end{tikzpicture}
\caption{Each of four intervals has two members, so its threshold is $3s$. The numbers inside are a waiting agent's values, for $n=10$ and $\varepsilon=1/2$, so $20s=1$. She keeps the right half, then selects the interval worth $11s$. If a member there values it at only $2s$, the waiting agent takes her place. If both members value it at least $3s$, all three can stay.}\label{fig:interval-search}
\end{figure}

\begin{algorithm}[htbp]
\caption{Assigning approximate proportional shares}\label{alg:approximate}
\begin{algorithmic}[1]
\State Set $s=(1-\varepsilon)/n$ and $q=2\lceil1/\varepsilon\rceil$. Start with one empty group on $[0,1]$.
\State Place all agents on the waiting list.
\While{an agent is waiting}
  \State Let $i$ be the waiting agent with the smallest index. Find an interval $J$ with $v_i(J)\ge(h_J+1)s$ by binary search.
  \If{a current member of $J$ values it at less than $(h_J+1)s$}
    \State Replace the member with the smallest index among them by $i$. Return the displaced member to the waiting agents.
  \Else
    \State Add $i$ to the group on $J$.
    \If{this group now has $q$ members}
      \State Ask each member for a mark dividing her value for $J$ in half.
      \State Split at the $(q/2)$th mark in left-to-right order, breaking ties by index.
      \State Give the left interval to the first $q/2$ members and the right interval to the others.
    \EndIf
  \EndIf
\EndWhile
\State Divide each group's interval among its members by Late--Early completion of their normalized restrictions.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:approximate} for the cake]
After a replacement, each member of the size-$h$ group still values the interval at least $hs$. When a group grows to size $h+1$, the admission test gives the required bound for all its members. At a split, each member values the original interval at least $qs$. Each of the first $q/2$ members values the left interval at least half as much as the original, and each of the others values the right interval at least half as much. This holds for tied marks and for every valid reply on a zero-value subinterval. The condition on every member's value therefore holds after every operation. At completion a member of a size-$h$ group receives at least $1/h$ of her value for its interval, hence at least $s$. The final intervals partition the cake.

To bound the number of searches, consider one group during a period in which its size is fixed at $h$. A replacement increases by one the number of its members who value the interval at least $(h+1)s$. There can be at most $h<q$ such replacements before the group grows. A new period begins only at initialization, when a group grows, or when a split creates two groups. Each growth increases $t$ by one, so there are at most $n$ growths. Each split increases the number of intervals by one, and after the first split there are at most $2n/q$ intervals. Thus there are $O(n)$ periods and $O(qn)$ searches on every execution. This also proves termination, since the threshold argument permits another step whenever $t<n$.

Store the values of both endpoints for each member when she enters a group or the group splits. This takes $O(1)$ evaluations per entering member and $O(q)$ per split. Testing the current members at admission then uses stored values. Each split uses $q$ cuts at most, since a half-value mark can be obtained by one prefix cut per member. There are at most $2n/q$ splits, so they use at most $2n$ cuts. Each search uses $O(\log n)$ evaluations. Finally the disjoint groups have sizes $h\le q$ with sum $n$. By \Cref{lem:late-early}, applied to the normalized restriction of each group's interval with $h$ in place of $n$ and all members in $T$, these divisions cost $O(n)$ cuts and $O(\sum h^2)=O(qn)$ evaluations. Since $q=O(1/\varepsilon)$, the protocol uses $O(n)$ cuts and $O(\varepsilon^{-1}n\log n)$ evaluations, which proves the cake part of \Cref{thm:approximate} with the bounds stated above.
\end{proof}

\subsection{Burnt cake}\label{sec:approx-burnt}

The protocol for burnt cake proceeds in phases. A phase receives an interval $J$, a set of $k$ agents, and an \emph{allowance} $T>0$ such that $c_i(J)\le kT$ for every agent $i$ of the phase, and it divides $J$ among these agents. The protocol consists of one phase with $J=[0,1]$, all $n$ agents, and $T=1/n$. A phase with few agents completes its interval exactly. A larger phase \emph{reserves} a few agents and \emph{routes} the others through a recursive partition of $J$ into \emph{cells}. A cell consists of an interval $I$, a set of $h$ routed agents, a depth, and an allowance $T_I$ such that $c_i(I)\le hT_I$ for every routed agent $i$ of the cell. The following lemma routes the agents of a cell at a given point.

\begin{lemma}[Routing at a point]\label{lem:round}
Let $I$ be an interval and $T>0$, and let $h\ge2$ agents satisfy $c_i(I)\le hT$. Let a point of $I$ divide it into a left part $I_L$ and a right part $I_R$. Given $c_i(I)$ and $c_i(I_L)$ for every agent, one can send $p$ of the agents to $I_L$ and the other $h-p$ agents to $I_R$, where $1\le p\le h-1$, so that $c_i(I_L)\le p\cdot hT/(h-1)$ for every agent $i$ sent to $I_L$ and $c_i(I_R)\le(h-p)\cdot hT/(h-1)$ for every agent $i$ sent to $I_R$.
\end{lemma}

\begin{proof}
For each agent, let $f_i=c_i(I_L)/c_i(I)$ if $c_i(I)>0$, and $f_i=0$ otherwise. Order the agents by increasing $f_i$, breaking ties by index, and write $f_{(1)}\le\cdots\le f_{(h)}$. Let $p$ be the smallest element of $\{1,\ldots,h-1\}$ with $f_{(p)}\le p/(h-1)$; it exists because $f_{(h-1)}\le1$. Send the first $p$ agents to $I_L$ and the others to $I_R$. Every agent sent to $I_L$ has $f_i\le f_{(p)}\le p/(h-1)$, so $c_i(I_L)\le p\,c_i(I)/(h-1)\le p\cdot hT/(h-1)$. If $p\ge2$, every agent sent to $I_R$ has $f_i\ge f_{(p-1)}>(p-1)/(h-1)$ by the choice of $p$; if $p=1$, then $f_i\ge0=(p-1)/(h-1)$. In both cases $c_i(I_R)=(1-f_i)c_i(I)\le(h-p)c_i(I)/(h-1)\le(h-p)\cdot hT/(h-1)$, which also holds when $c_i(I)=0$.
\end{proof}

\Cref{alg:burnt} describes a phase. For a cell $I$, write $W(I)=\sum_jc_j(I)$ for the total cost of $I$ to the reserved agents $j$ of the phase. Reserving $r$ agents costs a factor $k/(k-r)$ in the allowance, and each routing step at a cell with $h$ routed agents costs a factor $h/(h-1)$. The halving marks make $W$ decrease geometrically along every branch, so that a reserved agent can take any cell that still has many routed agents after $O(\log k)$ levels.

\begin{algorithm}[htbp]
\caption{A phase of the protocol for $(1+\varepsilon)$-proportional burnt cake cutting}\label{alg:burnt}
\begin{algorithmic}[1]
\Statex \textbf{Input:} an interval $J$, a set of $k$ agents, and an allowance $T$ with $c_i(J)\le kT$ for every agent $i$.
\Statex \textbf{Stage 1: small phases.}
\State Set $B=\lceil(128/\varepsilon)^2\rceil$.
\If{$k\le B$}
  \State Divide $J$ among the $k$ agents by \Cref{lem:copies} applied to the cake protocol of \Cref{prop:tradeoff} with $d=3$, and stop.
\EndIf
\Statex \textbf{Stage 2: reservation.}
\State Set $H=\lceil k^{3/4}\rceil$, $r=\lceil k/H\rceil$, and $D=\lceil2\ln k/\ln(4/3)\rceil$.
\State Reserve the $r$ agents with the smallest indices. Create the cell $J$ at depth $0$ with the other $k-r$ agents and allowance $kT/(k-r)$.
\Statex \textbf{Stage 3: routing.}
\While{some cell is unprocessed}
  \State Take an unprocessed cell $I$ with $h$ routed agents, depth $t$, and allowance $T_I$.
  \If{$h\le H$}
    \State Keep $I$ for a new phase with its routed agents and allowance $T_I$.
  \ElsIf{$t=D$ or $W(I)=0$}
    \State Set $I$ aside.
  \Else
    \State Each reserved agent $j$ with $c_j(I)>0$ marks the point of $I$ that halves her cost of $I$.
    \State Order the marks from left to right, breaking ties by index. Let $x$ be the first mark in this order such that the reserved agents whose marks are $x$ or precede it have total cost of $I$ at least $W(I)/2$.
    \State Split $I$ at $x$ and route its agents by \Cref{lem:round}. Both new cells have depth $t+1$ and allowance $hT_I/(h-1)$.
  \EndIf
\EndWhile
\Statex \textbf{Stage 4: assignment.}
\State Give the set-aside cells, from left to right, to the reserved agents in increasing order of index, one cell each. All other agents in set-aside cells and all remaining reserved agents receive empty pieces.
\State Run a phase on every kept cell.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:approximate} for burnt cake]
We show that the protocol returns a complete, connected, and $(1+\varepsilon)$-proportional division using $O(n)$ cuts and $O(n\log n+n/\varepsilon)$ evaluations, with absolute constants.

\paragraph{Invariants.} The initial cell satisfies $c_i(J)\le kT=(k-r)\cdot kT/(k-r)$ for every routed agent $i$. By \Cref{lem:round}, every split preserves the condition on cells and gives each new cell at least one routed agent. A phase splits no cell at depth $D$, and a kept cell has $h\le H<k$ routed agents, so the protocol terminates. A kept cell becomes a phase whose agents satisfy its condition. Every phase divides its interval: kept cells are divided by later phases, set-aside cells are assigned, and exact completions are complete by \Cref{lem:copies}. Every piece is a single interval or empty. Every interior boundary is a halving mark or a boundary returned by \Cref{lem:copies} applied to the protocol of \Cref{prop:tradeoff}, so it is a cut point.

\paragraph{The reserved agents.} Consider a split of a cell $I$ at the mark $x$. The reserved agents whose marks precede $x$ in the order have total cost of $I$ less than $W(I)/2$, so those whose marks are $x$ or follow it have total cost more than $W(I)/2$. Each of the latter has her mark at or to the right of $x$, so her cost of the left part is at most half her cost of $I$. Hence $W$ is at most $W(I)-W(I)/4=3W(I)/4$ on the left part. Similarly, the reserved agents whose marks are $x$ or precede it have total cost at least $W(I)/2$, and each of them has cost of the right part at most half her cost of $I$, so $W$ is at most $3W(I)/4$ on the right part. Every reserved agent has cost at most $kT$ for $J$, so a cell at depth $t$ has $W\le(3/4)^trkT$. At depth $D$, $(3/4)^D\le k^{-2}$ and $r\le k$, so $W\le T$. Thus every reserved agent has cost at most $T$ for every set-aside cell, whether it was set aside at depth $D$ or because $W=0$. The set-aside cells have disjoint sets of more than $H$ routed agents each, so there are at most $(k-r)/(H+1)<r$ of them, and each receives a distinct reserved agent.

\paragraph{The accumulated factor.} For $k>B$, we have $r\le k/H+1\le2k^{1/4}$, so $r/k\le2k^{-3/4}\le1/2$ and $\ln(k/(k-r))\le2r/k\le4k^{-3/4}$. Every routing step occurs at a cell with $h>H$ routed agents and multiplies the allowance by $h/(h-1)$, whose logarithm is at most $1/(h-1)\le1/H\le k^{-3/4}$. A routed agent takes part in at most $D\le7\ln k+1$ routing steps in a phase, because $2/\ln(4/3)<7$. Hence the allowance of a kept cell is at most the allowance $T$ of its phase times
\[
\exp\Bigl(\frac{5+7\ln k}{k^{3/4}}\Bigr)\le\exp\Bigl(\frac{16}{\sqrt k}\Bigr),
\]
where the inequality uses $\ln k\le(4/e)k^{1/4}$. A kept cell has at most $H\le k/2$ routed agents. Consider the phases with more than $B$ agents that an agent passes through, with sizes $k_1>k_2>\cdots>k_s$. Then $k_t\ge2^{s-t}k_s>2^{s-t}B$, so the product of their factors is at most
\[
\exp\Bigl(\frac{16}{\sqrt B}\sum_{t\ge0}2^{-t/2}\Bigr)=\exp\Bigl(\frac{16}{(1-2^{-1/2})\sqrt B}\Bigr)\le\exp(\varepsilon/2)\le1+\varepsilon,
\]
where we use $\sqrt B\ge128/\varepsilon$ and $\ln(1+\varepsilon)\ge\varepsilon/2$ for $0<\varepsilon<1$. Every phase therefore has allowance at most $(1+\varepsilon)/n$. A reserved agent who receives a set-aside cell has cost at most the allowance of her phase. An agent in an exact completion of a phase with $k$ agents, interval $J$, and allowance $T$ has cost at most $c_i(J)/k\le T$ by \Cref{lem:copies}. Every other agent receives the empty piece. The division is therefore $(1+\varepsilon)$-proportional.

\paragraph{Queries.} Store every agent's prefix costs at the endpoints of its current cell. A split of a cell with $h$ routed agents uses at most $r$ cuts for the halving marks, each a prefix cut, and $O(h+r)$ evaluations at the chosen mark; costs of the new cells follow by subtraction. Fewer than $k/H\le k^{1/4}$ cells split at each depth, and the routed agents of the cells at one depth are disjoint. A phase of $k>B$ agents therefore uses $O(Drk/H)=O(\sqrt k\log k)$ cuts and $O(D(k+rk/H))=O(k\log k)$ evaluations. Charge these queries equally to its $k$ agents. Along the phases that an agent passes through, the sizes $k_t>B$ satisfy $k_{t+1}\le\lceil k_t^{3/4}\rceil\le k_t^{7/8}$ and $k_t>2^{s-t}B$. Hence her charges amount to $O(\sum_tk_t^{-1/4})=O(1)$ cuts and $O(\sum_t\log k_t)=O(\log n)$ evaluations. Finally, each agent takes part in at most one exact completion, which has $h\le B$ agents. By \Cref{prop:tradeoff} with $d=3$ and \Cref{lem:copies}, a completion with $h\ge2$ agents uses $O(h)$ cuts and $O(h^{4/3}\log^{2/3}h)=O(h^{3/2})=O(h\sqrt B)=O(h/\varepsilon)$ evaluations, and a completion with one agent uses none. In total, the protocol uses $O(n)$ cuts and $O(n\log n+n/\varepsilon)$ evaluations.
\end{proof}
\section{Similar measures with arbitrary agents}\label{sec:similar}

Similarity allows a different approach from the recursion of \Cref{sec:unrestricted}. We may temporarily leave some similar agents short of proportionality, provided the slack of the other similar agents is sufficient to repair these shortfalls. We first state an explicit bound in terms of $K$ and $b$, then prove the redistribution and splitting lemmas that implement it. Throughout this section, $\mu_i$ denotes $v_i$ for the cake and $c_i$ for burnt cake. The \emph{signed deviation} of an agent $i$ with piece $A_i$ is $a_i=\mu_i(A_i)-1/n$ for the cake and $a_i=1/n-\mu_i(A_i)$ for burnt cake, so the piece is proportional exactly when $a_i\ge0$.

\Cref{def:similar} is always applied to the original measures restricted to a subinterval, without normalizing them separately. Thus the same $K$ remains valid throughout the recursion.

\begin{proposition}[Similar measures with arbitrary agents]\label{prop:mixed}
Suppose that all but $b$ agents are $K$-similar. Given $K$ and the set of similar agents, there exist deterministic protocols in the Robertson--Webb model that return complete proportional divisions of the cake and of the burnt cake using $O(n\log(K+1)+\min\{n,Kb\}\log n)$ cuts and $O(n\log n\log(K+1))$ evaluations.
\end{proposition}

\subsection{Repairing a provisional division}

The following lemma permits us to replace exact proportionality during the recursion by an inequality between the total slack and the total shortfall of the similar agents. Only the similar agents take part in the redistribution.

\begin{lemma}\label{lem:repair}
Consider a complete provisional division and a $K$-similar set $\mathcal G$ of $m$ agents. Suppose all agents outside $\mathcal G$ already receive proportional shares. Suppose that every endpoint of every interval of the provisional pieces of the agents in $\mathcal G$ is $0$, $1$, or a cut point. For $i\in\mathcal G$, suppose that the signed deviations $a_i$ are known. Define $P=\sum_{i\in\mathcal G}(a_i)_+$ and $N=\sum_{i\in\mathcal G}(-a_i)_+$. If $P\ge KN$, a complete proportional division can be obtained without changing the other agents' pieces, using $O(m)$ additional cuts and $O(m+q_0)$ evaluations, where $q_0$ is the total number of interval components of the similar agents' provisional pieces. All queries are prefix queries, and every new interior boundary is a cut point.
\end{lemma}

\begin{proof}
If $N=0$, the division is already proportional. Assume $N>0$. For the proof, choose a common dominating measure $\rho$ and write $\varphi_i=d\mu_i/d\rho$ for $i\in\mathcal G$. Similarity implies $\min_i\varphi_i\le\varphi_j\le K\min_i\varphi_i$ almost everywhere for every $j\in\mathcal G$. Let $\beta=\int\min_i\varphi_i\,d\rho$ and define a probability measure $\nu$ by $d\nu=(\min_i\varphi_i/\beta)\,d\rho$. Since $\varphi_j\le K\min_i\varphi_i$ and $\mu_j([0,1])=1$, we have $\beta\ge1/K>0$. Consequently $\beta\,\nu(S)\le\mu_i(S)\le K\beta\,\nu(S)$ for all $i\in\mathcal G$ and measurable $S$. The measure $\nu$ is used only in the analysis and is not supplied to the protocol.

Call an agent $i\in\mathcal G$ a \emph{donor} if $\mu_i(A_i)>1/n$ and a \emph{recipient} if $\mu_i(A_i)<1/n$. Each donor keeps a portion of her piece of measure exactly $1/n$ and puts the rest into a common pool. To find the retained portion, scan her interval components from left to right, evaluating their measures, and cut at most once inside the last retained component. Exact endpoint targets use the known endpoint instead of a new query. Each recipient keeps her piece. Process the recipients in increasing order of index. A recipient takes whole components of the pool until the next component would raise her measure above $1/n$, and then cuts that component to reach exactly $1/n$; she stops earlier if the pool is exhausted. The last recipient takes the entire remaining pool. The result is complete, every agent outside $\mathcal G$ keeps her piece, and every donor ends with measure exactly $1/n$.

For the cake, the donors are the agents with $a_i>0$, and donor $i$ puts into the pool a set of value $a_i$ to her, whose $\nu$-measure is at least $a_i/(K\beta)$. The pool therefore has $\nu$-measure at least $P/(K\beta)\ge N/\beta$. A recipient with deficit $y$ who reaches value $1/n$ takes a set worth $y$ to her, whose $\nu$-measure is at most $y/\beta$. After any earlier deficits have been filled, the remaining pool thus has $\nu$-measure at least the sum of the remaining deficits divided by $\beta$, so its value to the next recipient is at least her deficit. Hence no recipient stops early, and every recipient, including the last, ends with value at least $1/n$.

For burnt cake, the donors are the agents with $a_i<0$, and donor $i$ puts into the pool a set of cost $-a_i$ to her, whose $\nu$-measure is at most $-a_i/\beta$. The pool therefore has $\nu$-measure at most $N/\beta$. Every recipient other than the last ends with cost at most $1/n$. If the pool is exhausted before the last recipient $\ell$ is processed, she keeps her piece. Otherwise every earlier recipient $j$ reached cost exactly $1/n$ by taking a set of cost $a_j$ to her, whose $\nu$-measure is at least $a_j/(K\beta)$. The remaining pool then has $\nu$-measure at most $N/\beta-(P-a_\ell)/(K\beta)\le a_\ell/(K\beta)$, since $P\ge KN$, so its cost to $\ell$ is at most $a_\ell$. In both cases the resulting division is proportional.

There is at most one cut for each donor and at most one for each recipient other than the last. The initial donor scans use $O(q_0+m)$ evaluations. During redistribution, every scan either exhausts a pool component or finishes a recipient. The donors create only $O(q_0+m)$ components, so the remaining evaluations have the same bound. Values of components are differences of prefix evaluations at known marks. A cut inside a component is translated into a prefix target using its known left-endpoint value. Thus the protocol never queries the value of a disconnected set as a single operation.
\end{proof}

It will be convenient to use the equivalent condition
\begin{equation}\label{eq:repair-condition}
P-N\ge\frac{K-1}{K+1}(P+N).
\end{equation}
Indeed, multiplying by $K+1$ reduces this inequality to $2P\ge2KN$.

\subsection{Finding a dividing point by doubling the sample size}

At a recursive node, let $J=[u,e]$ be the interval, and let $k=p+q$ be the number of agents, where $k\ge2$, $p=\lfloor k/2\rfloor$, and $q=\lceil k/2\rceil$. All endpoint measures are known. The \emph{potential} of an agent $i$ assigned to this node is $\mu_i(J)/k$. An \emph{increment} of the potential is its change for the cake and the negative of its change for burnt cake, so a nonnegative increment never hurts the agent. If the node splits at $x$, define the \emph{deviation} $d_i(x)=\mu_i([u,x])-(p/k)\mu_i(J)$ for the cake and $d_i(x)=(p/k)\mu_i(J)-\mu_i([u,x])$ for burnt cake. In both cases, sending $i$ left gives her the increment $d_i(x)/p$, and sending her right gives her the increment $-d_i(x)/q$. These identities hold even when the potential is far from $1/n$.

Let $h$ be a similar reference agent with $V=\mu_h(J)>0$, chosen below, and define the \emph{coordinate} of a point $x\in J$ as $z=\mu_h([u,x])$ for the cake and $z=\mu_h([x,e])$ for burnt cake. For burnt cake, $d_i(x)=\mu_i([x,e])-(q/k)\mu_i(J)$. Common null sets imply that the similar agents' deviations are well-defined functions of $z$, even if several physical points have the same coordinate. For $z'<z$,
\begin{equation}\label{eq:secants}
\frac{z-z'}K\le d_i(z)-d_i(z')\le K(z-z').
\end{equation}
A \emph{trial} at $z\in(0,V)$ asks $h$ for a cut with prefix target $F_h(u)+z$ for the cake and $F_h(e)-z$ for burnt cake; for $z\in\{0,V\}$, it uses the corresponding endpoint of $J$ instead. It then evaluates the agents it consults at the resulting point, so a trial uses at most one cut and one evaluation per consulted agent.

Index the $m$ similar agents at the node from $1$ to $m$ in increasing order of their original indices, and use agent $1$ as $h$. For $1\le s\le m$, let $g_s(z)$ be the median of the deviations of agents $1,\ldots,s$ at $z$, that is, the entry of rank $\lceil s/2\rceil$ in increasing order. The bounds in \Cref{eq:secants} also hold for $g_s$, because increasing every entry of a list by an amount in a given interval increases each order statistic by an amount in that interval. Hence $g_s$ is continuous and strictly increasing. Every similar agent's deviation is negative at $0$ and positive at $V$, so $g_s$ has a unique zero $\xi_s$. Since $g_1$ is the deviation of $h$, its zero $\xi_1$ is $pV/k$ for the cake and $qV/k$ for burnt cake, and finding it requires no query.

\begin{lemma}\label{lem:root-search}
Suppose that $m\ge k/2$ and that every similar agent at the node assigns positive measure to $J$. Then one can find a point of $J$, either an endpoint of $J$ or a cut point, whose coordinate $z$ satisfies
\begin{equation}\label{eq:median-accuracy}
|g_m(z)|\le\frac{1}{8k(K+1)}\sum_{i=1}^m|d_i(z)|
\end{equation}
using $O(\log(2m)\log(K+1))$ cuts and $O(m\log(K+1))$ evaluations.
\end{lemma}

\begin{proof}
Write $\xi=\xi_m$ and $D=\sum_{i=1}^m|d_i(\xi)|$; the protocol does not need to know either quantity. At $\xi$, at least $s/2$ of the deviations of agents $1,\ldots,s$ are at least $g_s(\xi)$ if $g_s(\xi)>0$, and at most $g_s(\xi)$ if $g_s(\xi)<0$. Hence $s|g_s(\xi)|/2\le D$. Since $g_s(\xi_s)=0$, the lower bound in \Cref{eq:secants} for $g_s$ gives
\begin{equation}\label{eq:sample-distance}
|\xi_s-\xi|\le K|g_s(\xi)|\le 2KD/s.
\end{equation}

We first describe a step that, given a coordinate $w$, a sample size $s$, and $\eta\in(0,1)$, returns a coordinate within $\eta|w-\xi_s|$ of $\xi_s$. Evaluate $g_s(w)$ by a trial, and return $w$ if $g_s(w)=0$. Otherwise, by \Cref{eq:secants}, $\xi_s$ lies between $w$ and $w-Kg_s(w)$, so the interval between these two points, intersected with $[0,V]$, contains $\xi_s$ and has length at most $K^2|w-\xi_s|$. Bisect this interval $\lceil\log_2(K^2/\eta)\rceil$ times, keeping the half that contains $\xi_s$ according to the sign of $g_s$ at the midpoint, and return the midpoint of the final interval; stop early if some trial gives $g_s=0$. The step uses at most $\lceil\log_2(K^2/\eta)\rceil+1$ trials, each consulting agents $1,\ldots,s$.

Start at $w_1=\xi_1$, and repeatedly replace $s$ by $\min\{2s,m\}$ until $s=m$. At each new size $s$, apply the step with $\eta=1/8$ to the point obtained for the previous size, and call the result $w_s$. We claim that $|w_s-\xi|\le4KD/s$ for every size $s$ that is reached. For $s=1$, this follows from \Cref{eq:sample-distance}. At a new size $s$, the previous size is at least $s/2$, so by induction the previous point is within $8KD/s$ of $\xi$, and \Cref{eq:sample-distance} gives
\[
|w_s-\xi|\le |\xi_s-\xi|+|w_s-\xi_s|\le\frac{2KD}{s}+\frac18\left(\frac{8KD}{s}+\frac{2KD}{s}\right)\le\frac{4KD}{s}.
\]

Finally, apply the step once more to $w_m$ with $s=m$ and $\eta=1/(128K^2(K+1))$, and let $z$ be the result. Then $|z-\xi|\le D/(32mK(K+1))$, and \Cref{eq:secants} gives
\[
|g_m(z)|\le\frac{D}{32m(K+1)}
\qquad\text{and}\qquad
\sum_{i=1}^m|d_i(z)|\ge D-mK|z-\xi|\ge D/2.
\]
These inequalities and $k\le2m$ imply \Cref{eq:median-accuracy}, also when $D=0$. A final trial at $z$ produces the required point. There are $O(\log(2m))$ stages, each with $O(\log(K+1))$ trials, and every trial at sample size $s$ consults $s$ agents. The sample sizes sum to $O(m)$, which gives the claimed bounds.
\end{proof}

\subsection{Splitting a group with a few arbitrary agents}

Every arbitrary agent goes to a side that gives her a nonnegative increment. This can move the rank at which the similar agents are divided away from the median. The next lemma bounds the losses caused by this shift and by the error in locating the zero of the median.

\begin{lemma}\label{lem:mixed-split}
Suppose that a node has $t\le p/[2(K+1)]$ arbitrary agents and that its $m=k-t$ similar agents assign positive measure to $J$. Then the node can be split into groups of sizes $p$ and $q$ so that every arbitrary agent has a nonnegative increment and the increments $\Delta_1,\ldots,\Delta_m$ of the similar agents satisfy
\begin{equation}\label{eq:similar-gain}
\sum_{i=1}^m\Delta_i\ge\frac{K-1}{K+1}\sum_{i=1}^m|\Delta_i|.
\end{equation}
The split uses $O(\log(2k)\log(K+1))$ cuts and $O(k\log(K+1))$ evaluations.
\end{lemma}

\begin{proof}
Since $t\le p/4$, we have $m\ge k/2$. Apply \Cref{lem:root-search}, and evaluate all $k$ agents at the resulting point $x$. Write $d_i=d_i(x)$. Send each arbitrary agent left if $d_i\ge0$ and right otherwise. These choices fit since $t\le p\le q$, and each such agent has a nonnegative increment. Fill the remaining places on the left with the similar agents with the largest deviations, sending the rest right. Break ties by index. The evaluations at $x$ give the endpoint measures needed by the children.

Let $H=\sum_{i=1}^m|\Delta_i|$ and $B=\sum_{i=1}^m(-\Delta_i)_+$. Every term of $B$ comes from a similar agent sent left with $d_i<0$ or sent right with $d_i>0$; call such an agent a \emph{loss}. Losses of these two kinds cannot occur together, because every similar deviation on the left is at least every similar deviation on the right. Let $g=g_m(z)$ be the median similar deviation at $x$, where $z$ is the coordinate of $x$. Losses from agents with $|d_i|\le|g|$ contribute at most $|g|$ to $B$. Indeed, on the left there are at most $p$ such losses of at most $|g|/p$ each, and on the right there are at most $q$ of at most $|g|/q$ each. By \Cref{eq:median-accuracy} and $\sum_{i=1}^m|d_i|\le qH$, we have $|g|\le H/(8(K+1))$.

Order the similar deviations increasingly, with the $r$ agents sent right first. Both $r$ and the median rank $j=\lceil m/2\rceil$ belong to $[q-t,q]$. If an agent sent left has $d_i<-|g|$, her rank exceeds $r$ and is strictly below $j$. There are at most $t$ such agents. For each of them, all $r\ge q-t$ similar agents on the right contribute at least $|d_i|/q$ each to $H$. Thus these losses total at most $tqH/[p(q-t)]$. If an agent sent right has $d_i>|g|$, her rank exceeds $j$ and is at most $r$. Again there are at most $t$ such agents, and the $m-r\ge p-t$ similar agents on the left contribute at least $|d_i|/p$ each to $H$. These losses total at most $tpH/[q(p-t)]$. Both bounds are at most $tH/(p-t)$ since $q\ge p$. As losses of only one kind occur and $t\le p/[2(K+1)]$, we obtain
\[
B\le\frac{H}{8(K+1)}+\frac{tH}{p-t}\le\frac{H}{8(K+1)}+\frac{H}{2K+1}\le\frac{H}{K+1}.
\]
Now \Cref{eq:similar-gain} follows from $\sum_{i=1}^m\Delta_i=H-2B$. The query bounds follow from \Cref{lem:root-search} and the $k$ final evaluations.
\end{proof}

\subsection{The recursion and its query counts}

\begin{proof}[Proof of \Cref{prop:mixed}]
Start with all agents on $[0,1]$. A singleton receives its interval. At any other node, let $t$ be the number of arbitrary agents. If $t>p/[2(K+1)]$, complete the division of $J$ among the $k$ agents by the balanced recursion described below. Otherwise there is at least one similar agent. If all similar agents assign positive measure to $J$, apply \Cref{lem:mixed-split} and recurse on both children.

In the remaining case, all similar agents at the node assign measure zero to $J$ by similarity. For the cake, divide $J$ by balanced recursion among the $t$ arbitrary agents alone, giving the similar agents empty pieces. If $t=0$, give $J$ to the agent of smallest index at the node. For burnt cake, give $J$ to the similar agent of smallest index at the node and leave the others empty.

\paragraph{Balanced recursion.}
This is the divide-and-conquer protocol of \citet{EvP84}, with the order of the marks reversed for burnt cake. To complete a division among any group of agents, give a singleton the whole interval. Otherwise, using $J,k,p,q$ for the current interval and group sizes, ask each agent $i$ for a mark cutting off a left interval of measure $(p/k)\mu_i(J)$, using the prefix target $F_i(u)+(p/k)\mu_i(J)$. Use $u$ if $\mu_i(J)=0$. Order the marks increasingly for the cake and decreasingly for burnt cake, breaking ties by index. Split at the $p$th mark, send the first $p$ agents left and the remaining $q$ right, evaluate all agents at the boundary, and repeat on each side. By monotonicity, $d_i$ is nonnegative for agents sent left and nonpositive for agents sent right. Thus every increment is nonnegative. In the zero-measure case for the cake, restricting the group to the arbitrary agents also weakly increases their initial potentials since $t\le k$. In the corresponding case for burnt cake, every agent incurs zero cost.

\paragraph{Correctness.}
The provisional division is complete, and each agent receives at most one interval. At the root, every potential is $1/n$. Each arbitrary agent has a nonnegative increment at every split and a nonnegative net increment in every completion, so her provisional piece is proportional. For the similar agents, let $G_r$ be the sum of their increments in operation $r$ and let $H_r$ be the sum of the absolute values of these increments, counting a completion as one operation. By \Cref{eq:similar-gain}, $G_r\ge (K-1)H_r/(K+1)$ at every split, and $G_r=H_r$ at every completion. Summing over the similar agents and using telescoping and the triangle inequality gives
\[
P-N=\sum_i a_i=\sum_r G_r\ge\frac{K-1}{K+1}\sum_r H_r\ge\frac{K-1}{K+1}\sum_i |a_i|=\frac{K-1}{K+1}(P+N).
\]
Every interior boundary is a cut point. Record the measures of the similar agents' pieces and apply \Cref{lem:repair} if any similar agent falls short of proportionality. The resulting division is complete and proportional.

\paragraph{Query counts.}
At a node where we invoke \Cref{lem:mixed-split}, the costs are $O(\log(2k)\log(K+1))$ cuts and $O(k\log(K+1))$ evaluations. Since each child has at most $\lceil k/2\rceil$ agents, each agent belongs to at most two such nodes with sizes in $[2^j,2^{j+1})$ for any $j\ge1$. Thus there are at most $2n/2^j$ such nodes in this range. Summing over the ranges gives $\sum k=O(n\log n)$ and $\sum\log(2k)=O(n)$, the latter because $\sum_{j\ge1}(j+2)/2^j$ converges. Recording the provisional measures and repairing the division adds only $O(n)$ queries of each kind.

Whenever $t>p/[2(K+1)]$, we have $k\le3p<6(K+1)t$. In the zero-measure case, at most $t$ agents participate in balanced recursion. All groups on which we start these completions are disjoint, so they contain $O(\min\{n,Kb\})$ agents in total. Each such agent uses at most one cut and one evaluation per level for $O(\log n)$ levels. Adding these costs proves both bounds.
\end{proof}

\similarsummary*

\begin{proof}[Proof of \Cref{thm:similar}]
For fixed $K$ and $b=O(n/\log n)$, the bounds of \Cref{prop:mixed} are $O(n)$ cuts and $O(n\log n)$ evaluations. It remains to remove the assumption that the protocol knows $K$. Run the protocol of \Cref{prop:mixed} from the beginning with the guesses $K'=2,4,16,256,\ldots$ in place of $K$, each guess being the square of the previous one, and keep the given set of similar agents.

A run with $K'<K$ may violate \Cref{eq:secants} or the hypothesis of \Cref{lem:repair}, so every run follows these rules. At a node where the protocol would use similarity, it abandons the run if two similar agents disagree on whether $J$ has measure zero. In the search of \Cref{lem:root-search}, it always intersects the initial interval for bisection with $[0,V]$, performs the prescribed number of bisections unless a zero is found, and checks \Cref{eq:median-accuracy} with $K'$ in place of $K$ at the point that it returns. It abandons the run if this check or \Cref{eq:repair-condition} fails. During redistribution, it cuts within a component only for a target strictly between the known measures of the component's endpoints, and the scans in \Cref{lem:repair} stop when the pool runs out, even if a recipient still falls short. Finally, it accepts the resulting division only if the division is complete and every agent's guarantee holds, which it verifies by evaluating each agent's own interval components. This verification uses $O(n)$ evaluations, since the provisional division has at most $n$ intervals and the redistribution adds at most one cut per agent.

These rules keep every query legal and preserve the query bounds of \Cref{prop:mixed} for every guess, including a guess smaller than $K$. The protocol stops at the first accepted run, which comes no later than the run with the first guess $K'\ge K$, because the similar agents are then $K'$-similar. For fixed $K$, there are therefore a bounded number of runs, each with a bounded guess, which proves the theorem. When $b=0$, the explicit bounds of \Cref{prop:mixed} are preserved even if $K$ is not fixed, since the logarithms of the guesses double from one run to the next and so sum to $O(\log(K+1))$.
\end{proof}

\section{Lower bounds}
\label{sec:lower}

The evaluation bounds for similar measures raise a natural question: does proportionality become easier as the measures approach one another? We show that, for both problems, the deterministic $\Omega(n\log n)$ lower bound on the total number of queries persists for $K$-similar measures with $K$ arbitrarily close to one. We then prove the optimality claim in \Cref{thm:approximate}.

\subsection{Similar measures}\label{sec:lower-similar}

\nearuniformlower*

We derive \Cref{thm:near-uniform-lower} from the following bound for measures whose densities are close to uniform. Its constant does not depend on the size of the permitted perturbation. The bound assumes that interior boundaries are cut points; the proof of \Cref{thm:near-uniform-lower} removes this assumption.

\begin{proposition}[Near-uniform densities]\label{prop:near-uniform}
Let $n\ge6$ and $0<\eta\le1/2$. Any deterministic protocol in the Robertson--Webb model that returns a complete proportional division of the cake, or of the burnt cake, with interior boundaries only at cut points whenever every measure has a density in $[1-\eta,1+\eta]$ makes more than $\tfrac{n}{144}\lfloor\log_3(n/2)\rfloor-\tfrac12$ queries on some such profile.
\end{proposition}

Our proof adapts the valuation trees of \citet{EP11}. At every internal node of their tree, one child receives more value than either of the other two. We use a much smaller difference so that the resulting densities remain close to one. For burnt cake, the distinguished child instead receives less than either of the other two. The main additional point is a packing argument. For the cake, an upper density bound gives a lower length bound for every proportional piece; for burnt cake, a lower density bound gives an upper length bound, and completeness replaces disjointness. In both cases, a constant fraction of the pieces must have length very close to $1/n$. Counting all output components together then accommodates disconnected divisions.

\begin{proof}[Proof of \Cref{prop:near-uniform}]
Set $d=\lfloor\log_3(n/2)\rfloor$, $N=3^d$, $\alpha=\eta/8$, and $\sigma=\alpha/d$. Then $d\ge1$ and $0<\sigma\le\alpha\le1/16$. Let $\tau=1$ for the cake and $\tau=-1$ for burnt cake. We answer the protocol's queries adaptively, maintaining a nonempty collection of possible measures for each agent. All measures in these collections will satisfy the density promise.

\paragraph{The measure trees.}
For each agent, take a complete ordered ternary tree of depth $d$. Its nodes at depth $j$ correspond, from left to right, to the $3^j$ equal subintervals of $[0,1]$, so that its $N$ leaves correspond to the subintervals of length $1/N$. The \emph{mean density} of a node is the agent's measure of its interval divided by the interval's length; the root has mean density one. At every internal node with mean density $a$, one child, called \emph{special}, has mean density $a+2\tau\sigma$, and each of the other two children has mean density $a-\tau\sigma$, so that the children's measures sum to the parent's measure. For the cake, the special children play the role of the heavy children of \citet{EP11}, with a much smaller difference; for burnt cake, they are lighter than their siblings. The choice of the special child at each internal node specifies a measure once each leaf's measure is spread uniformly over its interval. The choices for different agents are independent.

A node at depth $j$ whose path from the root contains $h$ special edges has mean density $1+\tau\sigma(3h-j)$. In particular, a leaf whose path contains $h$ special edges has density
\begin{equation}
\label{eq:lower-leaf-density}
    D(h)=1+\tau\sigma(3h-d).
\end{equation}
Since $|3h-j|\le2j\le2d$, every mean density lies in $[1-2\alpha,1+2\alpha]\subseteq[1-\eta,1+\eta]$. In particular, every possible completion of the trees satisfies the promised density bounds and has strictly positive density.

\paragraph{Answering the queries.}
Initially no special children have been chosen. Choosing the special child of an internal node fixes the mean densities of all three children. We do so only after choosing the special children of all nodes on the path from the root to that node. Thus the part of the tree whose choices have been made is connected to the root. The adversary retains complete freedom over the remaining choices.

To reveal a path from the root to a specified leaf, keep the choices already made, and at each newly encountered internal node choose one of the two children off the path to be special. One such operation makes at most one additional edge special on any given path from the root to a leaf. Indeed, a second path either stays on the newly revealed path, none of whose newly fixed edges is special, or leaves it once and encounters no other newly made choices thereafter. This assertion also holds if the operation stops at an internal node.

Revealing the path to the leaf containing $x$ determines $F_i(x)$: add the measures of the siblings to the left of that path, and then add the appropriate fraction of the final leaf's measure. At a boundary between leaves, either adjacent leaf can be used; at $0$ and $1$, the prefix measure is already known. An evaluation query for $[x,y]$ is therefore answered by revealing at most two paths and returning $F_i(y)-F_i(x)$. Every subsequent completion preserves this answer.

Consider next a cut query from a point $x$ with amount $t$. First reveal a path that determines $F_i(x)$. We then locate the absolute target $F_i(x)+t$ by descending the tree from the root. At a node whose special child has been chosen, the measures of its children determine which child contains the target. At a node with mean density $a$ whose special child has not been chosen, let $\beta\in[0,1]$ be the fraction of that node's measure lying to the left of the target. The special child would receive the fraction $w_{\mathrm S}=(a+2\tau\sigma)/(3a)$ of this measure, and each other child the fraction $w_{\mathrm O}=(a-\tau\sigma)/(3a)$. If $\beta\le2w_{\mathrm O}$, make the right child special; the target is then in one of the other two children. If $\beta>2w_{\mathrm O}$, make the left child special. This also puts the target in a child that is not special, because $\beta>2w_{\mathrm O}=1-w_{\mathrm S}\ge w_{\mathrm S}$. Here $w_{\mathrm S}\le1/2$ is equivalent to $4\tau\sigma\le a$, which holds because $a\ge1-2\alpha\ge7/8$ and $4\sigma\le1/4$. If the target is a child boundary, return that boundary immediately. Otherwise continue until reaching a leaf, where its uniform density determines the answer. No newly fixed edge followed by this descent is special, so the descent is one further path revelation of the type just described. The returned coordinate is determined by the choices made and remains a correct answer under every completion.

Consequently, after $q_i$ queries to agent $i$, every path in that agent's tree has at most $2q_i$ special edges already fixed. The complete transcript imposes no conditions on the remaining choices: each answer was determined entirely by the choices made when it was given. Adaptively chosen query locations, including locations obtained from other agents, do not change this conclusion.

Run the protocol against these answers. If it exceeds the claimed number of queries before terminating, any completion of the current trees already gives an input with the required query cost. Otherwise, consider its final division $(A_1,\ldots,A_n)$, and write $Q=C+E$ for its number of queries. Since the protocol is deterministic, it gives this same division on every completion of the trees. Its guarantee of proportionality must therefore hold for every such completion.

\paragraph{A constant fraction of pieces have length close to $1/n$.}
Let $\ell_i$ be the Lebesgue measure of $A_i$, and put $x_i=\tau(n\ell_i-1)$. Every completed density lies in $[1-2\alpha,1+2\alpha]$. For the cake, proportionality gives $n\ell_i\ge nv_i(A_i)/(1+2\alpha)\ge1/(1+2\alpha)$, and for burnt cake it gives $n\ell_i\le nc_i(A_i)/(1-2\alpha)\le1/(1-2\alpha)$. In both cases
\begin{equation}
\label{eq:lower-length}
    x_i\ge-\frac{2\alpha}{1-2\alpha}\ge-\frac{16\alpha}7,
\end{equation}
since $\alpha\le1/16$. Moreover, $\sum_ix_i\le0$: for the cake, the pieces are disjoint, so $\sum_i\ell_i\le1$, and for burnt cake, the division is complete, so $\sum_i\ell_i=1$. Let $S$ be the set of agents $i$ with $x_i\le\alpha/2$, and let $m=|S|$. Then
\[
    0\ge\sum_{i=1}^nx_i\ge-\frac{16\alpha}7m+\frac\alpha2(n-m),
\]
and it follows that
\begin{equation}
\label{eq:lower-many-short-pieces}
    m\ge\frac{7n}{39}.
\end{equation}
Both \Cref{eq:lower-length} and the threshold $\alpha/2$ are necessary here: the factor $\alpha$ cancels, leaving a fraction of agents independent of $\eta$. Every $i\in S$ satisfies $n\ell_i\le1+\alpha/2$ for the cake and $n\ell_i\le1/(1-2\alpha)\le8/7$ for burnt cake, so $\ell_i<2/n$.

\paragraph{Completing the trees at the allocated pieces.}
The $C$ answers to cut queries divide the cake into at most $C+1$ intervals of positive length. Since every interior boundary of the division is among these answers, the total number of interval components assigned to the agents is at most $C+1$, after adjacent components of the same agent are merged. Components of length zero can be discarded because all measures are nonatomic.

For each component assigned to an agent $i\in S$, reveal the paths in that agent's tree to all leaves it intersects in positive length, using the same rule, under which no newly followed edge is special. Each such component has length less than $2/n\le1/N$, so it intersects at most two leaves in positive length. If $r_i$ is the number of these additional path revelations for agent $i$, their total satisfies
\begin{equation}
\label{eq:lower-extra-revelations}
    R:=\sum_{i\in S}r_i\le2(C+1).
\end{equation}
These operations are choices made by the adversary after seeing the output, not additional queries by the protocol. They preserve the entire transcript. Complete every remaining choice arbitrarily. Every leaf that intersects $A_i$ in positive length, for $i\in S$, now has a fully revealed path, and that path has at most $2q_i+r_i$ special edges.

The output must be proportional for this completion. For $i\in S$, the average density $\rho_i=\mu_i(A_i)/\ell_i$ is a weighted average of the densities of the leaves intersecting $A_i$ in positive length. For the cake, $\rho_i\ge1/(n\ell_i)\ge1/(1+\alpha/2)$, and for burnt cake, $\rho_i\le1/(n\ell_i)\le1/(1-\alpha/2)$. In both cases $\tau(\rho_i-1)\ge-(\alpha/2)/(1-\alpha/2)\ge-16\alpha/31$. Hence some leaf intersecting $A_i$ has a density $D$ with $\tau(D-1)\ge-16\alpha/31$. Let $h_i$ be the number of special edges on its path. By \Cref{eq:lower-leaf-density}, $\tau(D-1)=\sigma(3h_i-d)$, and $\alpha=\sigma d$, so $3h_i-d\ge-16d/31$, that is, $h_i\ge5d/31$. The revelation bound, on the other hand, gives $h_i\le2q_i+r_i$. Summing these inequalities over $S$, and then using \Cref{eq:lower-many-short-pieces,eq:lower-extra-revelations}, yields
\[
    \frac{nd}{36}<\frac{35nd}{1209}\le\sum_{i\in S}(2q_i+r_i)\le2Q+R\le2Q+2(C+1)\le4Q+2.
\]
Rearranging gives $Q>nd/144-1/2$, as claimed.
\end{proof}

\begin{proof}[Proof of \Cref{thm:near-uniform-lower}]
Let $\eta=\min\{1/2,\varepsilon/(2+\varepsilon)\}$. If every measure has a density in $[1-\eta,1+\eta]$, then the densities satisfy $f_i(x)/f_j(x)\le(1+\eta)/(1-\eta)\le1+\varepsilon$ almost everywhere, so all agents are $K$-similar. Let $\Pi$ be a protocol as in the theorem. We use the construction of the companion paper \citep{RPC26}. Fix an execution of $\Pi$ with $q$ queries and output $P$. Divide $[0,1]$ at both endpoints of every evaluated interval and at the starting point and the returned point of every cut query. This gives at most $2q+1$ segments. The boundaries of $P$ divide each segment $S$ into finitely many intervals. Let $J_S$ be the leftmost of them with positive length, and give all of $S$ to the agent that receives $J_S$ in $P$. Since $\Pi$ is deterministic, the resulting complete division $P'$ is determined by the answers to the queries.

We claim that $P'$ is proportional on every $K$-similar profile on which $\Pi$ receives these answers. Given such a profile, spread each agent's measure of each segment $S$ uniformly over $J_S$. The new measures are nonatomic probability measures and give every queried interval its original measure, so every recorded answer remains valid, and $\Pi$ may receive the same answers and return $P$ on the new profile. All agents' measures of $S$ are spread over the same interval $J_S$, so the new profile is also $K$-similar, and $P$ is proportional on it. Under the new measures, each agent's measure of her piece in $P$ equals her original measure of her piece in $P'$, which proves the claim.

Let $\Pi'$ run $\Pi$, compute $P'$, and then ask agent~$1$ for a cut of amount zero starting at each interior boundary of $P'$, of which there are at most $2q$. If every measure has a positive density, the only valid reply to such a cut is its starting point, so every interior boundary of $P'$ becomes a cut point. Hence $\Pi'$ returns a complete proportional division with interior boundaries only at cut points whenever every measure has a density in $[1-\eta,1+\eta]$, and it makes at most $3q$ queries. For $n\ge6$, \Cref{prop:near-uniform} therefore gives such a profile on which $3q>\tfrac{n}{144}\lfloor\log_3(n/2)\rfloor-\tfrac12$, so $\Pi$ makes $\Omega(n\log n)$ queries on it, with an absolute constant. For $2\le n\le5$, $\Pi$ makes at least one query on some such profile: a protocol without queries returns a fixed division, some piece $A_j$ of which contains an interval $I$ of positive length. On the profile in which every agent's measure is uniform on $I$, which is $K$-similar, every agent other than $j$ receives value zero for the cake, and agent $j$ has cost one for burnt cake.
\end{proof}

Since a protocol makes $E=(C+E)-C$ evaluations, \Cref{thm:near-uniform-lower} implies that, for every $\varepsilon>0$, a protocol of this kind that uses $o(n\log n)$ cuts needs $\Omega(n\log n)$ evaluations on some profile of $(1+\varepsilon)$-similar measures, with a constant independent of $\varepsilon$.

For every fixed $K>1$, this matches the evaluation bound of \Cref{thm:similar}, which uses $O(n)$ cuts. The restriction on interior boundaries is needed in the proof of \Cref{prop:near-uniform}: when all densities are constant on the leaves of a fixed grid, a protocol that knows the grid can divide every leaf into $n$ intervals of equal length, one for each agent, without any query. The proof of \Cref{thm:near-uniform-lower} avoids this issue, because the protocol must also succeed on the spread profile, which need not be constant on the leaves. When $K=1$, one agent can divide the cake into $n$ intervals of equal measure with $n-1$ cuts and no evaluations. Thus the lower bound separates identical measures from any positive allowance for variation, however small. The argument concerns deterministic protocols. For randomized protocols that may give an agent several intervals, no analogue of \Cref{thm:near-uniform-lower} is possible, since $O(n)$ queries suffice in expectation for all measures \citep{RPC26}. For connected divisions, we do not know whether a randomized $\Omega(n\log n)$ lower bound holds for near-uniform densities.

\subsection{Approximate proportionality for burnt cake}\label{sec:lower-approx}

\citet{FH18} state their lower bound for exact proportionality. Their proof extends to $(1+\varepsilon)$-proportionality. On their hard profiles, every cost density is at least $1/2$, so a piece of cost at most $(1+\varepsilon)/n$ has length at most $2(1+\varepsilon)/n$. Since $1+\varepsilon<2$, completeness then forces $\Omega_\varepsilon(n)$ pieces to have length at least $(1+\varepsilon)/(2n)$. The duals of these pieces have length at most $(1+\varepsilon)/n$ and average density at least $1/2$, which is what their adversary requires. Together with the endpoint argument of the companion paper \citep{RPC26}, which removes their assumption on the output, this gives the following proposition. We include a self-contained proof that uses a binary version of the adversary of \Cref{prop:near-uniform} with constant biases.

\begin{proposition}[Approximate proportionality for burnt cake]\label{prop:approx-burnt-lower}
Let $0<\varepsilon<1$ and $n\ge16/(1-\varepsilon)$, and put $d=\lfloor\log_2((1-\varepsilon)n/8)\rfloor$. Any deterministic protocol in the Robertson--Webb model that returns a complete $(1+\varepsilon)$-proportional division of the burnt cake on every profile makes more than $(1-\varepsilon)^3nd/1536-1/3$ queries on some profile.
\end{proposition}

\begin{proof}[Proof of \Cref{prop:approx-burnt-lower}]
We follow the proof of \Cref{prop:near-uniform} and describe the changes. Put $\alpha=(1+\varepsilon)/2$, so that $\varepsilon<\alpha<1$, and $\lambda=\alpha/d$. For each agent, take a complete ordered binary tree of depth $d$, whose nodes at depth $j$ correspond to the $2^j$ equal subintervals of $[0,1]$, and let $N=2^d$. At every internal node with mean density $a$, one child, called special, has mean density $a-\lambda$, and the other child has mean density $a+\lambda$. A node at depth $j$ whose path contains $h$ special edges has mean density $1+\lambda(j-2h)\in[1-\alpha,1+\alpha]$, which is positive, and a leaf whose path contains $h$ special edges has density $1+\alpha(1-2h/d)$.

Paths are revealed as before, by making every newly followed edge non-special, and one revelation makes at most one additional edge special on any path. For a cut descent at a node with mean density $a$ whose special child has not been chosen, the non-special child would receive the fraction $w=(a+\lambda)/(2a)>1/2$ of the node's measure. If the fraction $\beta$ of the node's measure to the left of the target is at most $w$, make the right child special. Otherwise make the left child special, so that the non-special right child covers the fractions in $[1-w,1]$, which contains $\beta$. In both cases the target lies in the non-special child or at the boundary. As before, after $q_i$ queries to agent $i$, every path in her tree has at most $2q_i$ special edges already fixed, and every completion of the trees is consistent with the transcript.

Run the protocol against these answers, let $P$ be its final division, and let $P'$ be the division obtained from the transcript and $P$ as in the proof of \Cref{thm:near-uniform-lower}. That argument, with every profile in place of every $K$-similar profile, shows that $c_i(P'_i)\le(1+\varepsilon)/n$ for every agent $i$ and every completion of the trees; here the protocol succeeds on the spread profile because it succeeds on every profile. Moreover, $P'$ is complete and has at most $2Q+1$ interval components, where $Q=C+E$ is the number of queries.

Let $\ell_i$ be the length of $P'_i$. Every completed density is at least $1-\alpha=(1-\varepsilon)/2$, so $\ell_i\le U/n$ for every agent, where $U=2(1+\varepsilon)/(1-\varepsilon)$. Let $T=4(1+\varepsilon)/(5+3\varepsilon)$, which is less than one, let $S$ be the set of agents with $\ell_i\ge T/n$, and let $m=|S|$. Completeness gives $n=n\sum_i\ell_i\le mU+(n-m)T$, so
\[
    m\ge\frac{1-T}{U-T}\,n=\frac{(1-\varepsilon)^2}{2(1+\varepsilon)(3+5\varepsilon)}\,n.
\]
Every component of $P'$ has length at most $U/n$. Since $1+\varepsilon<2$, we have $N\le(1-\varepsilon)n/8<n/(2U)$, so this length is less than $1/N$, and the component intersects at most two leaves in positive length. For each component of $P'_i$ with $i\in S$, reveal the paths to the leaves it intersects in positive length, and let $r_i$ be the number of these revelations. Their total satisfies $R:=\sum_{i\in S}r_i\le2(2Q+1)$. Complete the remaining choices arbitrarily.

For $i\in S$, the average density of $P'_i$ is at most $((1+\varepsilon)/n)/(T/n)=(5+3\varepsilon)/4$. Hence some leaf intersecting $P'_i$ has density $1+\alpha(1-2h_i/d)\le(5+3\varepsilon)/4$, where $h_i$ is the number of special edges on its path. Since $(5+3\varepsilon)/4-1=(1+3\varepsilon)/4$ and $2\alpha=1+\varepsilon$, this gives
\[
    h_i\ge\frac d2\Bigl(1-\frac{1+3\varepsilon}{2(1+\varepsilon)}\Bigr)=\frac{(1-\varepsilon)d}{4(1+\varepsilon)}.
\]
As before, $h_i\le2q_i+r_i$. Summing over $S$ gives
\[
    6Q+2\ge2Q+R\ge\sum_{i\in S}h_i\ge\frac{(1-\varepsilon)^3nd}{8(1+\varepsilon)^2(3+5\varepsilon)}>\frac{(1-\varepsilon)^3nd}{256},
\]
since $(1+\varepsilon)^2<4$ and $3+5\varepsilon<8$. Rearranging gives $Q>(1-\varepsilon)^3nd/1536-1/3$.
\end{proof}

\begin{proof}[Proof of the optimality claim in \Cref{thm:approximate}]
Fix $\varepsilon\in(0,1)$. Since $E=(C+E)-C$, it suffices to show that every such protocol makes $\Omega(n\log n)$ queries on some profile. For the cake, the argument of \citet{CF20} shows this for every deterministic protocol that gives every agent a piece of positive value, which every $(1-\varepsilon)$-proportional division does. For burnt cake, \Cref{prop:approx-burnt-lower} gives more than $(1-\varepsilon)^3nd/1536-1/3$ queries for every $n\ge16/(1-\varepsilon)$, where $d=\lfloor\log_2((1-\varepsilon)n/8)\rfloor$, which is $\Omega(n\log n)$ for fixed $\varepsilon$.
\end{proof}

\section{Randomization with a guaranteed linear cut budget}\label{sec:randomized}

The randomized protocol of \citet{EvP84} uses $O(n)$ cuts and $\Theta(n\log n)$ evaluations in expectation \citep{WS07}. We strengthen the cut guarantee to hold on every execution. The argument combines a tail bound for randomized selection with Late--Early completion as a fallback.

\randomizedbudget*

\begin{proof}
We first treat the cake, so all valuations are hungry. Consider the balanced divide-and-conquer recursion, but find each dividing mark by randomized selection. At a node with interval $J$, with left endpoint $u$, and $k\ge2$ agents, put $p=\lfloor k/2\rfloor$ and $q=k-p$. The values of both endpoints are known for every agent at the node. The target mark of agent $i$ is the unique point $x_i\in J$ satisfying $v_i([u,x_i])=(p/k)v_i(J)$. We seek the $p$th smallest target mark, breaking ties by agent index. The hungry assumption makes each target mark unique, so evaluating agent $i$ at a queried mark $x$ determines whether $x_i<x$, $x_i=x$, or $x_i>x$.

Maintain the candidates whose target marks can still have the desired rank. Choose a uniformly random candidate, ask its cut query, and evaluate the other candidates at its mark. These answers determine the pivot's rank among the candidates. Either the desired mark has been found, or retain the appropriate side and adjust the desired rank. When the mark is found, evaluate every agent at that mark to initialize the children. Send the $p$ agents with the smallest target marks left and the remaining $q$ agents right. Each agent sent left values its child interval at least $p/k$ times its value of $J$; each agent sent right values its child at least $q/k$ times its value of $J$. Starting with value one at the root, induction gives every leaf agent value at least $1/n$. The leaf intervals form a complete connected division.

\paragraph{Expected queries before imposing a budget.}
If $m$ candidates remain, at least half the possible pivot ranks leave at most $3m/4$ candidates on either side. Call such a pivot successful. Conditional on the entire history, its probability is at least $1/2$. Every other pivot leaves at most $m$ candidates. Thus the expected number of candidates after one step is at most $7m/8$, and the expected sum of the candidate counts during a selection beginning with $k$ agents is at most $8k$. Each step uses one cut query and at most the current candidate count in evaluation queries. Including the final evaluation of all $k$ agents, a node therefore uses $O(k)$ evaluation queries in expectation, uniformly over the valuations and previous random choices.

After $h(k)=1+\lceil\log_{4/3}k\rceil$ successful pivots, selection must have terminated, since the number of surviving candidates would be less than one. Its number of cut queries is consequently bounded in expectation by $2h(k)=O(1+\log k)$. The sizes in the balanced division tree depend only on $n$. Summing over its internal nodes $r$, they satisfy $\sum_r k_r=O(n\log n)$ and $\sum_r h(k_r)=O(n)$. For the second bound, nodes with $2^j\le k_r<2^{j+1}$ number $O(n/2^j)$: any agent belongs to at most two nodes in this size range along its path. Summing $O(n(j+1)/2^j)$ over $j\ge1$ gives the claim. The first bound follows because the groups at any depth partition the agents and the tree has $O(\log n)$ depths. Hence the unrestricted randomized execution uses $O(n)$ cut queries and $O(n\log n)$ evaluation queries in expectation.

\paragraph{A tail bound for the cuts.}
Choose an absolute constant $B$ so that $S:=\sum_r h(k_r)\le Bn$ for every $n$, where the sum is over the internal nodes. Process the nodes in a fixed traversal order. Each pivot is successful with conditional probability at least $1/2$, including when the current group depends on all earlier pivots. Couple these indicators to independent Bernoulli variables with success probability $1/2$, so that each actual indicator is at least its coupled variable. After the protocol terminates, extend the sequence with independent Bernoulli variables. If the protocol has not terminated after $N$ pivots, fewer than $S$ successes have occurred: a completed node uses at most $h(k_r)$ successes, and the current node has not yet reached its sufficient number.

Take $N=4\lceil Bn\rceil$, so that $S\le N/4$. If $Z$ denotes the total number of cut queries in the unrestricted randomized execution, the coupling and the multiplicative Chernoff bound give
\[
\Pr(Z>N)\le\Pr\bigl(\operatorname{Bin}(N,1/2)<S\bigr)\le\Pr\bigl(\operatorname{Bin}(N,1/2)\le N/4\bigr)\le e^{-N/16}.
\]
The bound is uniform over all hungry profiles.

\paragraph{Imposing the cut budget.}
Run this randomized procedure until it finishes or would make its $(N+1)$st cut query. In the latter case, discard the provisional division and apply Late--Early completion to the original cake. By \Cref{lem:late-early}, this deterministic procedure uses $O(n)$ additional cut queries and $O(n^2)$ evaluation queries and returns a connected proportional division. Thus every execution is correct and uses at most $N+O(n)=O(n)$ cut queries, including all abandoned queries.

Under the same random choices, truncation cannot increase the number of evaluation queries made by the randomized part. The fallback occurs only on the event $Z>N$, so its expected evaluation cost is at most $O(n^2)e^{-N/16}$. Adding this to the previously proved $O(n\log n)$ expectation proves the theorem for the cake. The protocol uses only prefix queries, and every interior boundary of its divisions is a cut point. For burnt cake, apply \Cref{lem:copies} with $J=[0,1]$ to it. Hungry costs give hungry virtual valuations, the virtual profile does not depend on the random choices, and each query is answered by at most one query of the same type. Hence the cut bound holds on every execution and the evaluation bound holds in expectation.
\end{proof}

\paragraph{Connected and disconnected pieces.} For connected protocols required to work on all profiles, a budget of $o(n\log n)$ cuts on every execution forces $\Omega(n\log n)$ evaluations in expectation on some profile, for both problems. Indeed, \citet{APT26} proved that randomized protocols that give each agent a single interval need $\Omega(n\log n)$ queries in expectation in the restricted model of \citet{WS07}, and the companion paper extends this bound to the Robertson--Webb model and to burnt cake \citep{RPC26}. Their hard instances contain intervals of measure zero, so we do not claim a matching lower bound for the hungry measures of \Cref{thm:randomized}.

When an agent may receive several intervals, the companion paper gives randomized protocols for both problems that use $O(n)$ cuts and $O(n)$ evaluations in expectation and return $O(n)$ intervals \citep{RPC26}; for the cake, this answers a question of \citet{AIMP26}. Their cut bounds hold in expectation, which permits rare executions with many more than linearly many cuts. \Cref{thm:randomized} instead bounds the number of cuts on every execution and returns connected pieces, but it uses $O(n\log n)$ evaluations in expectation and assumes hungry measures. The truncation argument above reduces the problem of combining the two guarantees (\Cref{oq:randomized}) to a tail bound. Suppose that, on every input, a randomized protocol always returns a complete proportional division, uses $O(n)$ evaluations in expectation, and makes more than $cn$ cuts with probability $O(1/n)$, for a constant $c$. Stopping it before its $(\lceil cn\rceil+1)$st cut and applying Late--Early completion in that event, through \Cref{lem:copies} for burnt cake, gives at most $cn+33n$ cuts on every execution and $O(n)+O(n^2)\cdot O(1/n)=O(n)$ evaluations in expectation, by \Cref{lem:late-early}. For a protocol with $O(n)$ cuts in expectation, Markov's inequality bounds the probability of this event only by a constant.

\section{Open questions}\label{sec:open-questions}

\begin{openquestion}[label={oq:unrestricted}]
For arbitrary measures, what is the optimal tradeoff between cuts and evaluations for deterministic protocols that return a complete proportional division of the cake \citep{AIMP26} or of the burnt cake: for every cut budget between $n$ and $n\log n$, how many evaluations are necessary and sufficient? In particular, can $O(n)$ cuts and $O(n\log n)$ evaluations suffice?
\end{openquestion}

For both problems, the question is open whether or not each agent must receive a single interval. As a first step, can one fixed budget of $cn$ cuts, for an absolute constant $c$, suffice for $n^{1+o(1)}$ evaluations?

\begin{openquestion}[label={oq:randomized}]
When each agent may receive several intervals, can a randomized protocol return a complete proportional division of the cake, or of the burnt cake, for arbitrary measures using $O(n)$ cuts on every execution and $O(n)$ evaluations in expectation on every input?
\end{openquestion}

The companion paper achieves $O(n)$ queries of both kinds in expectation for both problems \citep{RPC26}, and by the discussion in \Cref{sec:randomized} it suffices to show that some such protocol exceeds $cn$ cuts only with probability $O(1/n)$.

\FloatBarrier
\bibliography{cut-eval-tradeoff}

\end{document}